\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,array,tabularx}
\usepackage{enumitem}
\usepackage{placeins}
\usepackage{microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}

\hypersetup{
  pdftitle={Exact Basket-Call Dimension Reduction and Sharp Comonotonicity Errors in Multi-Asset Martingale Optimal Transport},
  pdfauthor={James Kurz}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\numberwithin{table}{section}
\numberwithin{figure}{section}

\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\cx}{\preceq_{\mathrm{cx}}}
\newcommand{\Vup}{V^{\uparrow}}
\newcommand{\Mart}{\mathcal{M}}
\newcommand{\Martup}{\mathcal{M}^{\uparrow}}
\newcommand{\half}{\tfrac12}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\Pbar}{\overline{P}}
\newcommand{\lean}[1]{{\small\path{#1}}}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\mean}{mean}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}

\title[Basket-call reduction and comonotonicity errors in MOT]{Exact Basket-Call Dimension Reduction and\\ Sharp Comonotonicity Errors in Multi-Asset\\ Martingale Optimal Transport}
\author{James Kurz}
\address{Independent Researcher}
\email{james.kurz@gmail.com}
\date{December 2026}
\thanks{ORCID: \href{https://orcid.org/0009-0005-1784-7675}{0009-0005-1784-7675}. JEL Classification: G12, G13, C61. Companion Lean~4 formalization and verification scripts: \url{https://github.com/jameskurz-filecoin/math-finance} and \href{https://doi.org/10.5281/zenodo.25570890}{doi:10.5281/zenodo.25570890}.}

\begin{document}

\begin{abstract}
We study two-date martingale laws with prescribed one-dimensional marginals. For a basket call with nonnegative weights, requiring the date-one vector to be comonotone leaves the robust upper price unchanged in every dimension. The same holds for the maximum of two affine functions with ordered slopes plus integrable separable terms. The proof exchanges scalar measures on and off exercise and needs only first moments. For $d$ assets with at most $m_x$ and $m_y$ atoms per marginal at the two dates, the price is therefore the value of a linear program with $O(d^2m_xm_y)$ variables. The optimizer can depend on the strike. We give a three-asset market in which the sum of two calls loses $1/8$ under the restriction, as does the sum of pairwise products. For this quadratic payoff we bound the loss by $\frac{d-2}{d-1}\sum_{i<j}\tau_i\tau_j$, where $\tau_i$ is the root mean square increment, and show that the coefficient is sharp for every $d\ge2$. On the unit cube the largest loss lies between $\lfloor d^2/8\rfloor/8$ and $d(d-2)/24$, and both bounds equal $1/8$ for three assets. If some three-asset optimizer has at most three paths, the bound holds with terminal standard deviations in place of the $\tau_i$ and the sharp coefficient $1/\sqrt6$. The finite-support call theorem, the counterexamples and the principal quadratic bounds are formalized in Lean~4.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{One factor at the first date}
Suppose that a single factor drives all assets at the first of two dates. We ask how much this assumption lowers a robust upper price. For a basket call with nonnegative weights it costs nothing. Two calls priced together can already incur a loss.

Let $d\ge1$ and let $\mu_i\cx\nu_i$ be Borel laws on $\R$ in convex order with finite first moments. Write $\Mart(\mu,\nu)$ for the laws of $(X,Y)$ with
\[
 X_i\sim\mu_i,\qquad Y_i\sim\nu_i,\qquad \E[Y\mid X]=X .
\]
In $\Martup(\mu,\nu)$ we also require $X_i=F_{\mu_i}^{-1}(U)$ for a common uniform rank $U$ on $(0,1)$. Write $V_d(C)$ and $\Vup_d(C)$ for the respective suprema of $\E C(Y)$. Both sets are nonempty by Strassen's theorem \cite{Strassen}. If the convex order failed for some asset, both would be empty.

\begin{theorem}[Exact basket-call and two-branch reduction]\label{thm:call}
For every $d\ge1$, $w\in[0,\infty)^d$ and $K\in\R$, let $C(y)=(w\cdot y-K)_+$. More generally one may take
\begin{equation}\label{eq:branches}
 C(y)=\max\{a\cdot y+c_0,b\cdot y+c_1\}+\sum_{i=1}^d f_i(y_i),
 \qquad a_i\le b_i ,
\end{equation}
where $a,b\in\R^d$, $c_0,c_1\in\R$ and each $f_i$ is Borel and $\nu_i$-integrable. For every $\pi\in\Mart(\mu,\nu)$ some $\pi^\uparrow\in\Martup(\mu,\nu)$ satisfies $\E_{\pi^\uparrow}C(Y)\ge\E_\pi C(Y)$. Both suprema are attained and $V_d(C)=\Vup_d(C)$.
\end{theorem}

The proof in Section~\ref{sec:call} rests on the fact that all assets in a date-one state share one exercise probability. Once the exercise decision is fixed, the payoff is linear and only scalar terminal laws matter. Remark~\ref{rem:signs} covers basket puts and weights of either sign. For finite supports the same observation removes the products over assets from the pricing problem, and Section~\ref{sec:lp} gives an exact linear program with $O(d^2m_xm_y)$ variables for marginal support sizes bounded by $m_x$ and $m_y$ at the respective dates.

The date-one law of $\pi^\uparrow$ is fixed, but its conditional terminal laws may depend on $K$. Section~\ref{sec:dichotomy} gives a market in which no comonotone model is optimal for the strikes $1$ and $2$ at once, and the sum of the two calls has the same pricing error as a quadratic payoff. A spread call in the same section shows that a gap can also appear when the two slope vectors are incomparable.

\subsection{Quadratic prices}
For the quadratic problem assume $d\ge2$ and finite second moments. We suppress the payoff argument in $V_d$ and $\Vup_d$ when the payoff is
\begin{equation}\label{eq:payoff}
 c_d(y)=\sum_{1\le i<j\le d}y_iy_j .
\end{equation}
Since
\begin{equation}\label{eq:basket}
 (y_1+\dots+y_d)^2=y_1^2+\dots+y_d^2+2c_d(y)
\end{equation}
and the diagonal terms have fixed expectations, the pricing error for the squared basket is twice that for $c_d$.

\subsection{Prior results on supermodular payoffs}
Hiew, Lim, Pass and Souza \cite{HLPS} study this question for $d$ assets and $N\ge2$ dates, with payoffs $\sum_t c_t(x_t)$ in which every $c_t$ is supermodular. For $d=2$ their Theorem~2.3 shows that some optimal model has a comonotone date-one law, provided the marginals of each asset form an irreducible sequence and mild continuity and moment conditions hold. If $c_1$ is strictly supermodular, every optimal model has this property. In our setting this says that, for irreducible marginals, the reduction to one factor is exact for the payoff $y_1y_2$. In their Section~4.2, Example~4.2 shows that the reduction fails for $d=3$, already for the payoff \eqref{eq:payoff}. They exhibit marginals for which no optimal model is comonotone at date one. We use the numbering of version~3 of their preprint. Their example motivates the quantitative question for $c_d$.

\subsection{Quadratic error bounds}
For $i\ne j$ let $W_{ij}$ be the largest value of $\E[Y_iY_j]$ over two-asset market models with marginals $\mu_i,\mu_j,\nu_i,\nu_j$, and put $W=\sum_{i<j}W_{ij}$. We study the two gaps
\[
  G_d=V_d-\Vup_d,\qquad H_d=W-\Vup_d .
\]
The first is the pricing error. The second compares the comonotone price with the sum of the pair prices, which may exceed $V_d$. Write $x_i(u)=F_{\mu_i}^{-1}(u)$ and
\begin{gather*}
  B=\sum_{i<j}\int_0^1x_i(u)x_j(u)\dd u,\qquad
  \sigma_i^2=\operatorname{Var}Y_i,\qquad
  \tau_i^2=\E\bigl[(Y_i-X_i)^2\bigr]=\sigma_i^2-\operatorname{Var}X_i,\\
  S_\sigma=\sum_{i<j}\sigma_i\sigma_j,\qquad S_\tau=\sum_{i<j}\tau_i\tau_j .
\end{gather*}
The quantities $B$, $S_\sigma$ and $S_\tau$ can be read off from the marginals, and $W$ requires only two-asset programs. Our first quadratic bound needs no bound on the supports.

\begin{theorem}[Scale-free bound]\label{thm:general}
Let $d\ge2$ and let $\mu_i\cx\nu_i$, $i=1,\dots,d$, be Borel probability laws on $\R$ with finite second moments. Then
\begin{equation}\label{eq:chain}
  0\ \le\ G_d\ \le\ H_d\ \le\ \frac{d-2}{d-1}\,(W-B)\ \le\ \frac{d-2}{d-1}\,S_\tau\ \le\ \frac{d-2}{d-1}\,S_\sigma .
\end{equation}
The constant is sharp for every $d$. Over all markets with a positive denominator,
\begin{equation}\label{eq:sup}
  \sup\frac{G_d}{S_\tau}=\sup\frac{H_d}{S_\tau}=\sup\frac{H_d}{S_\sigma}=\frac{d-2}{d-1},
\end{equation}
and finitely supported markets suffice for each supremum. There are markets with $G_d=H_d=\frac{d-2}{d-1}(W-B)$ and $W>B$. For $d\ge3$ the first and the third supremum in \eqref{eq:sup} are not attained.
\end{theorem}

For $d=2$ both gaps vanish, so the reduction to one factor is exact for all marginals with finite second moments. The next theorem concerns bounded price ranges. Put
\begin{equation}\label{eq:DE}
  D_d=\sup G_d,\qquad E_d=\sup H_d,\qquad\text{over all }\mu_i\cx\nu_i\text{ on }[0,1],\ i=1,\dots,d .
\end{equation}

\begin{theorem}[Bounded range]\label{thm:main}
Let $R>0$ and let $\mu_i\cx\nu_i$ be Borel probability laws on $[a_i,a_i+R]$ for $i=1,\dots,d$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $d=3$,
\begin{equation}\label{eq:main}
  W-\tfrac{R^2}{8}\ \le\ \Vup_3\ \le\ V_3\ \le\ W ,
\end{equation}
and there is a market with $V_3-\Vup_3=R^2/8$. In particular $D_3=E_3=\frac18$, and both suprema are attained.
\item For every $d\ge2$ we have $W-\frac{d(d-2)}{24}R^2\le\Vup_d\le V_d\le W$, and
\begin{equation}\label{eq:cube}
  \frac{\lfloor d^2/8\rfloor}{8}\ \le\ D_d\ \le\ E_d\ \le\ \frac{d(d-2)}{24}.
\end{equation}
\end{enumerate}
\end{theorem}

The bounds in \eqref{eq:cube} agree for $d=2$ and $d=3$. For $d\ge4$ we do not know the exact constants. For the squared basket \eqref{eq:basket} all bounds on price differences double. In particular the sharp constant for three assets is $R^2/4$.

We next restrict the number of paths in a three-asset optimizer. By a \emph{path} of a model we mean an atom of the law of $(X,Y)$. Put $Q_\sigma=\sum_i\sigma_i^2$ and $Q_\tau=\sum_i\tau_i^2$.

\begin{theorem}[Three paths]\label{thm:three}
Let $d=3$, and suppose that some optimizer of the unrestricted problem $V_3$ has at most three paths. Then
\begin{equation}\label{eq:three}
  G_3\ \le\ H_3\ \le\ \min\Bigl\{\frac{S_\sigma}{\sqrt6},\ \frac{S_\tau}{2},\ \frac{Q_\sigma}{\sqrt{12}},\ \frac{Q_\tau}{\sqrt8}\Bigr\}.
\end{equation}
Each of the four constants is sharp in this class, for $G_3$ and for $H_3$. The two constants for variance sums are attained.
\end{theorem}

Table~\ref{tab:constants} lists what we know for three assets with and without the restriction on paths. An interval marks an open question. For $S_\tau$ the constant is the same with and without the restriction. For $S_\sigma$ and $Q_\sigma$ the three-path constants fail for $H_3$ in general, and we do not know whether they hold for $G_3$. For $Q_\tau$ the question is open for both gaps.

\begin{table}[ht]
\caption{Suprema for three assets, over markets with a positive denominator. An interval contains the supremum.}
\label{tab:constants}
\small
\renewcommand{\arraystretch}{1.3}
\begin{tabular}{@{}lcccc@{}}
\toprule
Numerator & $S_\sigma$ & $S_\tau$ & $Q_\sigma$ & $Q_\tau$\\
\midrule
$G_3$ & $[1/\sqrt6,\,1/2]$ & $1/2$ & $[1/\sqrt{12},\,1/2]$ & $[1/\sqrt8,\,1/2]$\\
$H_3$ & $1/2$ & $1/2$ & $[1/\sqrt8,\,1/2]$ & $[1/\sqrt8,\,1/2]$\\
$G_3$ or $H_3$, at most three paths & $1/\sqrt6$ & $1/2$ & $1/\sqrt{12}$ & $1/\sqrt8$\\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Which bound to use]\label{rem:compare}
On intervals of length $R$ one may take the smaller of the two bounds. Let $d\ge3$, and suppose that all $\tau_i$ equal $\tau>0$. Then $\frac{d-2}{d-1}S_\tau=\frac{d(d-2)}{2}\tau^2$, and this is smaller than $\frac{d(d-2)}{24}R^2$ if and only if
\[
  R>\sqrt{12}\,\tau .
\]
The threshold does not depend on $d$. For $d=3$ the comparison is between $\frac32\tau^2$ and the attained constant $R^2/8$. If all $\sigma_i$ equal $\sigma$, then $R>\sqrt{12}\,\sigma$ is sufficient, because $\tau_i\le\sigma_i$. Here $R/\sqrt{12}$ is the standard deviation of the uniform law on the interval. So the volatility bound is the better one for marginals that are more concentrated than the uniform law, and it is the only one of the two that applies to unbounded prices.
\end{remark}

\subsection{Method}
The quadratic upper bounds are constructive. For each pair of assets we take an optimal two-asset model with a comonotone date-one law. For general marginals such a model exists by an exchange argument (Section~\ref{sec:two}), which needs neither duality nor irreducibility. At a common date-one rank, each asset then has $d-1$ candidate terminal laws, one from each pair in which it takes part. We average the \emph{laws} and couple the $d$ averages through a single uniform variable (Section~\ref{sec:mix}). By concavity of the maximal product moment, the averaged model keeps at least the fraction $1/(d-1)$ of the excess $W_{ij}-\int x_ix_j$ of every pair at the same time. This gives \eqref{eq:chain}. Section~\ref{sec:sharp} contains two families of markets that show sharpness. For bounded ranges, the terms discarded in this argument are kept and grouped into triples of assets. Section~\ref{sec:scalar} bounds each triple by $\frac14$ through an inequality for six scalar random variables, and Section~\ref{sec:cube} gives the lower bound for many assets by copying a three-asset market. Section~\ref{sec:three} treats three-path optimizers by an explicit rearrangement of two rows. Section~\ref{sec:short} considers a simpler construction for three assets, which extends one optimal pair by a third asset. It can lose $\frac15$ for a poor choice of the optimal pair model, so it does not prove Theorem~\ref{thm:main} without a selection rule.

\subsection{Relation to earlier work}
Table~\ref{tab:prior} places the results among the papers closest to them. Further background on the vectorial problem is in Lim \cite{Lim} and in Eckstein, Guo, Lim and Ob\l\'oj \cite{EGLO}. As recalled in \cite[Remark~2.9]{HLPS}, the latter authors found a condition on the marginals, called linear increments, under which the reduction does hold for two dates, quadratic payoffs and any number of assets.

\begin{table}[t]
\caption{Closest prior work. The first four papers treat a single asset, so the coupling between assets at date one does not arise.}
\label{tab:prior}
\small
\begin{tabularx}{\textwidth}{@{}L{3.75cm}L{2.55cm}YL{3.15cm}@{}}
\toprule
Work & Setting & Main result used for comparison & Date-one coupling of assets\\
\midrule
Beiglb\"ock, Henry-Labord\`ere, Penkner 2013 \cite{BHP} & One asset, finitely many dates & No duality gap between robust price and semi-static hedging & Not applicable\\\addlinespace
Beiglb\"ock, Juillet 2016 \cite{BJ} & One asset, two dates & Variational principle; left-curtain coupling & Not applicable\\\addlinespace
Beiglb\"ock, Nutz, Touzi 2017 \cite{BNT} & One asset, two dates & Quasi-sure duality with dual attainment for general marginals & Not applicable\\\addlinespace
Nutz, Stebegg, Tan 2020 \cite{NST} & One asset, several dates & Left-monotone transports; strong duality & Not applicable\\\addlinespace
Hiew, Lim, Pass, Souza 2023 \cite{HLPS} & $d$ assets, $N\ge2$ dates, supermodular $c_t$ & Structure of optimizers and a reduced algorithm for $d=2$ & Exact for $d=2$ (irreducible marginals); can fail for $d\ge3$\\\addlinespace
Present paper & $d$ assets, two dates, ordered affine branches & Theorems~\ref{thm:call} and~\ref{thm:lp}, exact LP of polynomial size & Exact in every dimension\\\addlinespace
Present paper & $d$ assets, two dates, payoff \eqref{eq:payoff} & Bounds \eqref{eq:chain}, \eqref{eq:main}, \eqref{eq:cube} & Error at most $\frac{d-2}{d-1}S_\tau$, sharp; at most $R^2/8$ for $d=3$, attained\\
\bottomrule
\end{tabularx}
\end{table}

\section{Setting and elementary facts}\label{sec:setup}

For the quadratic results, given laws $\mu_1,\dots,\mu_d$ and $\nu_1,\dots,\nu_d$ on $\R$ with $\mu_i\cx\nu_i$ and finite second moments, let $\Mart(\mu,\nu)$ be the set of laws of $(X,Y)\in\R^d\times\R^d$ with $X_i\sim\mu_i$, $Y_i\sim\nu_i$ and $\E[Y\mid X]=X$. A set in $\R^d$ is a \emph{chain} if any two of its points are comparable in the coordinatewise order. A law on $\R^d$ is \emph{comonotone} if its support is a chain, and $\Martup(\mu,\nu)$ is the subset of $\Mart(\mu,\nu)$ in which the law of $X$ is comonotone. We write $\wedge$ and $\vee$ for coordinatewise minimum and maximum, and
\[
  V_d=\max_{\Mart(\mu,\nu)}\E[c_d(Y)],\qquad \Vup_d=\max_{\Martup(\mu,\nu)}\E[c_d(Y)] .
\]
In the quadratic setting all variables are square integrable. The chain characterization below holds without moment assumptions.

For a finite measure $\mu$ on $\R$ with distribution function $F_\mu(y)=\mu((-\infty,y])$ we use the left-continuous quantile function $F_\mu^{-1}(t)=\inf\{y\in\R:F_\mu(y)\ge t\}$ for $0<t<\mu(\R)$, so that $F_\mu^{-1}(t)\le y$ if and only if $t\le F_\mu(y)$. The infimum is over the whole line, also for laws on $[0,1]$.

\begin{lemma}\label{lem:chain}
A law on $\R^d$ with marginals $\mu_1,\dots,\mu_d$ is comonotone if and only if it is the law of $(F_{\mu_1}^{-1}(U),\dots,F_{\mu_d}^{-1}(U))$ with $U$ uniform on $(0,1)$. In particular it is unique.
\end{lemma}
\begin{proof}
Let the support $S$ of the law of $X$ be a chain, and put $A_i=\{x\in S:x_i\le t_i\}$. If $x\in A_i\setminus A_j$ and $x'\in A_j\setminus A_i$, then $x_i<x'_i$ and $x'_j<x_j$, which is impossible in a chain. So the sets $A_i$ are ordered by inclusion and $\Prob(X_1\le t_1,\dots,X_d\le t_d)=\min_iF_{\mu_i}(t_i)$. The quantile vector has the same distribution function. Conversely, the range of the quantile vector is a chain, and so is its closure.
\end{proof}

\begin{lemma}\label{lem:exist}
The sets $\Mart(\mu,\nu)$ and $\Martup(\mu,\nu)$ are nonempty and weakly compact, and $\pi\mapsto\E_\pi[Y_iY_j]$ and $\pi\mapsto\E_\pi[X_iX_j]$ are weakly continuous on them. All maxima above are attained.
\end{lemma}
\begin{proof}
By Strassen's theorem \cite{Strassen} there are martingale kernels $k_i$ from $\mu_i$ to $\nu_i$. For any coupling of the $\mu_i$ at date one we can draw the $Y_i$ from $k_i(X_i,\cdot)$ conditionally independently, so both sets are nonempty. Fixed marginals give tightness. Let $Z=(X,Y)$. For $K>0$,
\[
  |Z|^2\,\ind\{|Z|^2>K\}\ \le\ 2d\sum_{l=1}^{2d}Z_l^2\,\ind\{Z_l^2>K/(2d)\},
\]
because the largest $Z_l^2$ is at least $|Z|^2/(2d)$. The expectation of the right side depends only on the marginals and tends to $0$ as $K\to\infty$. So $|Z|^2$ is uniformly integrable over all couplings of the $2d$ marginals. Therefore $\E[Y_iY_j]$, $\E[X_iX_j]$ and $\E[f(X)(Y_i-X_i)]$ with $f$ bounded and continuous are weakly continuous. The martingale condition can be tested with such $f$, which makes $\Mart(\mu,\nu)$ closed. By Lemma~\ref{lem:chain} comonotonicity fixes the law of $X$, so $\Martup(\mu,\nu)$ is closed as well.
\end{proof}

If the marginals are finitely supported, these are finite linear programs. The projection of a $d$-asset model to two assets is a two-asset model, since $\E[(Y_i,Y_j)\mid X_i,X_j]=(X_i,X_j)$ by the tower property. This proves
\begin{equation}\label{eq:easy}
  \Vup_d\le V_d\le W .
\end{equation}

For probability laws $P,Q$ on $\R$ with finite second moments we define
\begin{equation}\label{eq:M}
  M(P,Q)=\max_\gamma\int ab\dd\gamma(a,b),
\end{equation}
where $\gamma$ runs over all couplings of $P$ and $Q$. Write $\mean(P)$ for the mean of $P$, and $s_P(t)=P((t,\infty))$.

\begin{lemma}\label{lem:M}
\begin{enumerate}[label=\textup{(\roman*)}]
\item The maximum in \eqref{eq:M} is attained by the comonotone coupling, and therefore
\[
  M(P,Q)=\int_0^1F_P^{-1}(t)\,F_Q^{-1}(t)\dd t .
\]
\item $M$ is jointly concave. For weights $w_k\ge0$ with $\sum_kw_k=1$,
\[
  \sum_kw_kM(P_k,Q_k)\le M\Bigl(\sum_kw_kP_k,\ \sum_kw_kQ_k\Bigr)\qquad\text{(finite sums)}.
\]
\item $M(P,Q)\ge\mean(P)\mean(Q)$.
\item If $P$ and $Q$ are supported in $[0,1]$, then
\begin{equation}\label{eq:Munit}
  M(P,Q)=\int_0^1\!\!\int_0^1\min\{s_P(t),s_Q(v)\}\dd t\dd v .
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
For real $a$ put $e_a(t)=\ind\{a>t\}-\ind\{0>t\}$. Then $a=\int_\R e_a(t)\dd t$ and $|a|=\int_\R|e_a(t)|\dd t$. By Fubini's theorem $\int ab\dd\gamma=\iint\int e_a(t)e_b(v)\dd\gamma\dd t\dd v$. Expanding the product, the inner integral is $\gamma(a>t,\,b>v)$ plus terms that depend only on $P$ and $Q$. Always $\gamma(a>t,\,b>v)\le\min\{s_P(t),s_Q(v)\}$, and for the comonotone coupling the two events are nested and equality holds. This proves (i). On $[0,1]$ the integrals can be restricted to $t,v\in[0,1]$, where $\ind\{0>t\}=0$, and this gives (iv). For (ii), mix the maximizing couplings of the pairs $(P_k,Q_k)$ with weights $w_k$. The result is a coupling of the two mixtures. For (iii) use the product coupling.
\end{proof}

\subsection{A static benchmark}
If one drops the martingale constraint, a single terminal coupling maximizes every nonnegatively weighted call. We record the argument to distinguish this static price from the value in Theorem~\ref{thm:call}.

\begin{lemma}\label{lem:static}
For integrable terminal marginals $\nu_i$, write $Q_i=F_{\nu_i}^{-1}$. Over all couplings of these marginals, the largest expectation of $(w\cdot Y-K)_+$ for $w\ge0$ is
\[
 \max_{0\le p\le1}\left\{\sum_i w_i\int_{1-p}^1 Q_i(u)\dd u-Kp\right\}.
\]
The common quantile coupling attains it for every $K$.
\end{lemma}
\begin{proof}
If an event $D$ has probability $0<p<1$, put $t_i=Q_i(1-p)$. Then
\[
 \E[Y_i\ind_D]\le p t_i+\E[(Y_i-t_i)_+]=\int_{1-p}^1 Q_i(u)\dd u .
\]
The equality follows by integrating the positive part above rank $1-p$ and holds also at atoms. The bound is immediate for $p=0,1$. Apply it on the exercise event and sum with weights $w_i$. Conversely, with $Y_i=Q_i(U)$ the reward $(w\cdot Y-K)\ind\{U>1-p\}$ realizes the displayed expression for each $p$ and is bounded by the call. The expression is continuous in $p$ by integrability.
\end{proof}

The martingale constraint can bind even with two assets. Let both terminal laws and the first initial law be fair coins, and let $X_2=1/2$. Then $Y_1=X_1$ and $\Prob(Y_2=1\mid X)=1/2$. Thus $(Y_1+Y_2-1)_+$ has price $1/4$ under every model, whereas its static price is $1/2$. Exactness of the date-one reduction does not remove this difference.

\section{Exact reduction for one kink}\label{sec:call}

\subsection{The finite exchange}
\begin{proof}[Proof of Theorem~\ref{thm:call} for finite supports]
Subtract the first affine branch and the separable terms in \eqref{eq:branches}. Their expectations are finite and fixed by the marginals. This leaves the call with $w=b-a\ge0$ and $K=c_0-c_1$. The models form a nonempty compact polytope, since they are carried by the product of the finite supports. Among the models that maximize the call choose one that also maximizes $\E[(\sum_i X_i)^2]$. We show that its date-one support is a chain.

Suppose that it contains two incomparable states $x,x'$. Consider the conditional laws of $Y$ in these two rows, and label an outcome by $1$ if $w\cdot Y>K$ and by $0$ otherwise. Name the rows so that their conditional probabilities $p$ and $q$ of label $1$ satisfy $p\le q$. We shall construct new rows with means $x\wedge x'$ and $x\vee x'$. For each asset the sum of the two terminal laws is preserved, and so are the four label masses.

\emph{Scalar exchange.} Fix a coordinate. Let $a_1,a_0$ be the parts of its terminal law in the row of $x$ with labels $1$ and $0$, and let $b_1,b_0$ be the parts in the row of $x'$. The tuple $(a_1,a_0,b_1,b_0)$ has masses $(p,1-p,q,1-q)$. Write $m(\eta)=\int z\dd\eta(z)$, $A=m(a_1+a_0)$ and $B=m(b_1+b_0)$. We look for a new tuple with the same masses and the same sum, whose first row has mean $\min(A,B)$ and whose exercised moment is at least $m(a_1+b_1)$. If $A\le B$, keep the tuple. If $A>B$ and $p=q$, interchange the rows. There remains the case $A>B$ and $p<q$, in which $q>0$ and $p<1$. Put
\[
 s=p/q,\qquad t=(q-p)/(1-p),\qquad u=(1-s)b_1,\qquad v=t a_0 .
\]
Then $u\le b_1$ and $v\le a_0$, and both have mass $q-p$. If $m(u)\le m(v)$, use
\[
 (s b_1,\ b_0+u,\ a_1+v,\ (1-t)a_0).
\]
The first row now has law $b_1+b_0$ and mean $B$. The exercised moment changes by $m(v)-m(u)\ge0$. If $m(u)>m(v)$, first form
\[
 (s b_1,\ b_0+v,\ a_1+u,\ (1-t)a_0).
\]
This preserves the combined exercised law $a_1+b_1$ and gives the first row the mean $L=B-m(u)+m(v)<B<A$. The mixture of the original tuple with weight $(B-L)/(A-L)$ and of the last tuple with weight $(A-B)/(A-L)$ has first-row mean $B$ and the same exercised moment. In every case all four masses and the sum of the measures are unchanged, so the second row has mean $\max(A,B)$.

\emph{Reassembly.} For each row and label the $d$ scalar measures have the same mass. If it is positive, couple them by the product of their normalizations, multiplied by this mass. If it is zero, there is nothing to couple. The labelled reward, which pays $w\cdot Y-K$ on label $1$ and nothing on label $0$, has total expectation over the two rows equal to the sum over $i$ of $w_i$ times the exercised moment of asset $i$, less $K(p+q)$. It does not decrease, because $w_i\ge0$. Before the exchange it was the call value of the two rows. After the exchange a label need not describe exercise, but the call dominates the labelled reward pointwise. So the call value of the two rows does not decrease.

Let $\varepsilon>0$ be at most the mass of either old row. Remove mass $\varepsilon$ from each of them and add mass $\varepsilon$ of each new row, at the states $x\wedge x'$ and $x\vee x'$. The initial marginals are preserved because $\{x_i,x'_i\}=\{(x\wedge x')_i,(x\vee x')_i\}$ as multisets. The terminal marginals and the martingale property hold by construction, also if a new state was already present. The new model is still optimal for the call, and $\E[(\sum_iX_i)^2]$ increases by
\[
 2\varepsilon\Big(\sum_i(x_i-x'_i)_+\Big)\Big(\sum_i(x'_i-x_i)_+\Big)>0
\]
as one sees by expanding the squares. Both factors are positive because $x$ and $x'$ are incomparable. This contradicts the choice of the model. So the date-one support is a chain, and by Lemma~\ref{lem:chain} the model belongs to $\Martup(\mu,\nu)$. It attains $V_d(C)$, which proves all assertions.
\end{proof}

\subsection{Borel marginals with finite first moments}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:call}]
Since the $Y_i$ and $f_i(Y_i)$ are integrable, we may subtract fixed expectations as above and work with the call. Rounding the two dates separately can destroy the martingale property, so we discretize by conditional expectations.

\emph{Discretization.} Let $(X,Y)$ have law $\pi\in\Mart(\mu,\nu)$. Partition $\R$ into the intervals $[k2^{-n},(k+1)2^{-n})$ with $-n2^n\le k<n2^n$ and the two tails $(-\infty,-n)$ and $[n,\infty)$. Let $\mathcal F_n$ be the finite $\sigma$-field generated by the cells of $X_1,\dots,X_d$, and let $\mathcal G_n$ be generated by the cells of all $X_i$ and $Y_i$. The partitions are refined as $n$ grows. So these $\sigma$-fields increase, and together they generate $\sigma(X)$ and $\sigma(X,Y)$, respectively. Set
\[
 X^n=\E[X\mid\mathcal F_n],\qquad Y^n=\E[Y\mid\mathcal G_n].
\]
Since $\mathcal F_n\subset\mathcal G_n$ and $\E[Y\mid X]=X$, we have $\E[Y^n\mid\mathcal F_n]=\E[Y\mid\mathcal F_n]=X^n$. Conditioning on $X^n$, which is $\mathcal F_n$-measurable, gives $\E[Y^n\mid X^n]=X^n$. Hence $(X^n,Y^n)$ is a martingale model with finitely many values, and its marginals are in convex order. By L\'evy's upward theorem $(X^n,Y^n)\to(X,Y)$ in $L^1$.

\emph{Passage to the limit.} The finite result, applied to the marginals of $(X^n,Y^n)$, gives a law $\rho_n$ with the same marginals and a comonotone date-one law, under which the call has at least the value $\E(w\cdot Y^n-K)_+$. By the $L^1$ convergence, each scalar marginal of $\rho_n$ converges weakly to the corresponding $\mu_i$ or $\nu_i$ and has uniformly integrable absolute values in $n$. By a union bound the laws $\rho_n$ are tight. For $z=(x,y)\in\R^{2d}$ and $T>0$,
\[
 \|z\|_1\ind\{\|z\|_1>T\}
 \le 2d\sum_{j=1}^{2d}|z_j|\ind\{|z_j|>T/(2d)\},
\]
because the largest $|z_j|$ is at least $\|z\|_1/(2d)$. So $\|z\|_1$ is uniformly integrable under the laws $\rho_n$. Pass to a weakly convergent subsequence with limit $\rho$. Its marginals are $\mu_i$ and $\nu_i$. By truncation and uniform integrability, the integrals of every continuous function of at most linear growth converge along the subsequence. In particular $\int h(x)(y_i-x_i)\dd\rho=0$ for every bounded continuous $h$. A finite signed measure on $\R^d$ is determined by its integrals of bounded continuous functions, so $\int\ind\{x\in A\}(y_i-x_i)\dd\rho=0$ for every Borel set $A$. Hence $\rho\in\Mart(\mu,\nu)$.

\emph{Comonotonicity.} Let $\lambda_n$ and $\lambda$ be the date-one laws of $\rho_n$ and $\rho$. Along the subsequence $\lambda_n\otimes\lambda_n\to\lambda\otimes\lambda$ weakly. The set of comparable pairs in $\R^d\times\R^d$ is closed and has full measure under every $\lambda_n\otimes\lambda_n$. By the portmanteau theorem it has full measure under $\lambda\otimes\lambda$. If two points of $\supp\lambda$ were incomparable, they would have neighborhoods $O,O'$ of positive $\lambda$-mass such that no point of $O$ is comparable with a point of $O'$, a contradiction. So $\supp\lambda$ is a chain and $\rho\in\Martup(\mu,\nu)$ by Lemma~\ref{lem:chain}.

\emph{Conclusion.} The call is continuous and of linear growth. Passing to the limit in $\E_{\rho_n}(w\cdot Y-K)_+\ge\E(w\cdot Y^n-K)_+$ gives the asserted inequality with $\pi^\uparrow=\rho$, and therefore $V_d(C)=\Vup_d(C)$. For attainment consider sequences in $\Mart(\mu,\nu)$ or in $\Martup(\mu,\nu)$. Their marginals are fixed, so the tail bound and the closedness arguments above apply without change and show that both sets are weakly compact. They are nonempty by the kernel construction in the proof of Lemma~\ref{lem:exist}, which uses only first moments. The expectation of the call is weakly continuous on them and attains its maximum. The terms subtracted at the beginning have the same expectation under every model, so continuity of the $f_i$ is not needed.
\end{proof}

\begin{remark}[Puts and weights of either sign]\label{rem:signs}
Interchanging the two branches in \eqref{eq:branches} covers the case $a\ge b$, and in particular basket puts $(K-w\cdot y)_+$ with $w\ge0$. For arbitrary $a,b\in\R^d$ put $\theta_i=1$ if $a_i\le b_i$ and $\theta_i=-1$ otherwise. The substitution of $(\theta_iX_i,\theta_iY_i)$ for $(X_i,Y_i)$ preserves the martingale property and the convex order of the marginals, and it turns the slopes into $\theta_ia_i\le\theta_ib_i$. By Theorem~\ref{thm:call} some unrestricted optimizer has a date-one law for which $(\theta_1X_1,\dots,\theta_dX_d)$ is comonotone. One factor therefore still suffices at date one, but assets with $\theta_i=-1$ move against the others. The common quantile coupling itself need not be optimal, as Proposition~\ref{prop:spread} shows.
\end{remark}

\section{An exact polynomial-size linear program}\label{sec:lp}

In this section $\mu_i\cx\nu_i$ have finite supports. Let $m_{x,i}=|\supp\mu_i|$ and $m_{y,i}=|\supp\nu_i|$, with respective maxima $m_x$ and $m_y$ over $i$. List the atoms of $\nu_i$ as $z_{ij}$ with masses $n_{ij}>0$. The cumulative masses of the $\mu_i$, taken in increasing order of the atoms, split $(0,1)$ into $R$ intervals, where
\[
 R\le 1+\sum_i(m_{x,i}-1).
\]
On the $r$-th interval the common quantile vector has a constant value $x_r=(x_{r1},\dots,x_{rd})$. Write $w_r^X$ for the length of this interval, which should not be confused with the basket weights $w_i$. At each split point some coordinate jumps, so the rows $x_1\le\dots\le x_R$ are distinct. By Lemma~\ref{lem:chain} the comonotone date-one law gives mass $w_r^X$ to $x_r$.

For a model with this date-one law put $D=\ind\{w\cdot Y>K\}$ and set
\[
 \lambda_r=\Prob(X=x_r,D=1),\qquad
 p^e_{rij}=\Prob(X=x_r,D=e,Y_i=z_{ij})
\]
for $e\in\{0,1\}$. So $\lambda_r/w_r^X$ is the conditional exercise probability in row $r$, and the label $D$ is common to all assets. We keep these scalar quantities as variables and drop the joint terminal law. The resulting program does not prescribe which vectors of terminal atoms may carry the label $1$. Nothing is lost, because the call dominates the labelled reward for any choice of labels.

\begin{theorem}[Exact polynomial-time formulation]\label{thm:lp}
Let $w\in[0,\infty)^d$ and $K\in\R$. The unrestricted price $V_d(C)$ of the call $C(y)=(w\cdot y-K)_+$ is
\begin{equation}\label{eq:lpobj}
 \max_{\lambda,p}\ \sum_{r=1}^R\left(\sum_{i,j}w_i z_{ij}p^1_{rij}-K\lambda_r\right)
\end{equation}
over nonnegative variables $\lambda_r,p^e_{rij}$ subject to
\begin{equation}\label{eq:lp}
\begin{aligned}
 \sum_j p^1_{rij}&=\lambda_r,&\quad
 \sum_j p^0_{rij}&=w_r^X-\lambda_r &&(r,i),\\
 \sum_j z_{ij}(p^0_{rij}+p^1_{rij})&=w_r^X x_{ri} &&&&(r,i),\\
 \sum_r(p^0_{rij}+p^1_{rij})&=n_{ij} &&&&(i,j).
\end{aligned}
\end{equation}
There are $R+2R\sum_i m_{y,i}=O(d^2m_xm_y)$ variables and $3Rd+\sum_i m_{y,i}$ equality constraints, some of them redundant. If $w$, $K$ and all atoms and masses are rational, the price can be computed exactly in time polynomial in the binary length of these data.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:call} some model in $\Martup(\mu,\nu)$ attains the unrestricted price. The quantities $\lambda_r,p^e_{rij}$ of this model satisfy \eqref{eq:lp} by the definition of the labels, the martingale property and the terminal marginals. Their objective value is the expected call. So the program is feasible, and its value is at least the price.

Conversely, take any feasible point. The mass equations imply $0\le\lambda_r\le w_r^X$. For each $r,e$ the scalar measures $p^e_{r,i}=\sum_j p^e_{rij}\delta_{z_{ij}}$ all have the same mass $s$, equal to $\lambda_r$ or $w_r^X-\lambda_r$. For $s>0$ put the measure
\[
 \delta_{x_r}\otimes\left(s\bigotimes_{i=1}^d (p^e_{r,i}/s)\right)
\]
on paths, and the zero measure for $s=0$. Sum over rows and labels. By \eqref{eq:lp} the result has the required row masses, row means and terminal marginals, so it is a model in $\Martup(\mu,\nu)$. The labelled reward $e(w\cdot Y-K)$ integrates to the objective at the given point, and it is bounded by the call. So the objective is at most the price. This proves that the value of the program is the price, and that it is attained.

Each row contributes one variable $\lambda_r$, two variables per terminal atom of each asset, and three equations per asset. Each terminal atom adds one equation. Since $R\le dm_x$, the number of variables is $O(d^2m_xm_y)$. For rational data the coefficients are obtained by sorting cumulative sums, subtracting neighboring ones and forming the products in \eqref{eq:lpobj} and \eqref{eq:lp}. All sums can be written over the product of the input denominators, whose binary length is at most that of the input. So the program has polynomial binary length, and rational linear programs can be solved exactly in polynomial time \cite[Chapter~13]{Schrijver}.
\end{proof}

For comparison, the program over all paths has $\prod_i(m_{x,i}m_{y,i})$ variables, which is $(m_xm_y)^d$ for uniform sizes. For the payoff \eqref{eq:branches} use $w=b-a$ and $K=c_0-c_1$, and add $c_0+\sum_i\int(a_i z+f_i(z))\dd\nu_i(z)$ to the price. The complexity statement extends if $a,b,c_0,c_1$ and the values of the $f_i$ on the supports are rational.

Two hypotheses can be examined separately. The second half of the proof turns every feasible point into a martingale model. So if the convex order fails for some asset, then \eqref{eq:lp} has no solution. The condition $w\ge0$ enters only through Theorem~\ref{thm:call}. For arbitrary $w\in\R^d$ the same proof shows that the program computes $\Vup_d(C)$. To obtain $V_d(C)$ for such $w$, apply the theorem after the change of signs in Remark~\ref{rem:signs}.

\begin{corollary}[A sparse optimizer]\label{cor:sparse}
Under the assumptions of Theorem~\ref{thm:lp}, some model in $\Martup(\mu,\nu)$ attains the unrestricted price with at most $2R(1+\sum_i(m_{y,i}-1))$ paths.
\end{corollary}
\begin{proof}
Take an optimal solution of the program. In the second half of the proof of Theorem~\ref{thm:lp}, use the common quantile coupling in place of the product for each row and label of positive mass. The labelled reward is unchanged, so the resulting model is optimal. Each coupling has at most $\sum_i(m_{y,i}-1)$ interior breakpoints, and hence at most $1+\sum_i(m_{y,i}-1)$ paths. There are at most $2R$ couplings.
\end{proof}

\section{One and two strikes on the sharp market}\label{sec:dichotomy}

\subsection{A market with error \texorpdfstring{$1/8$}{1/8}}\label{sec:market}

Table~\ref{tab:free} specifies a market through its unrestricted optimizer. We call it the \emph{sharp market}, because it attains the constant in Theorem~\ref{thm:main}(a). Figure~\ref{fig:market} shows it together with the comonotone optimizer.

\begin{table}[ht]
\caption{The unrestricted optimizer (left) and the comonotone optimizer (right). Each path in the right table has mass $\frac14$.}
\label{tab:free}
\small
\begin{tabular}[t]{@{}ccc@{}}
\toprule
Mass & $X$ & $Y$\\
\midrule
$\frac14$ & $(\half,\half,\half)$ & $(0,0,0)$\\[2pt]
$\frac14$ & $(\half,\half,\half)$ & $(1,1,1)$\\[2pt]
$\frac12$ & $(0,1,\half)$ & $(0,1,\half)$\\
\bottomrule
\end{tabular}
\hspace{1.2cm}
\begin{tabular}[t]{@{}ccc@{}}
\toprule
$X$ & First outcome $Y$ & Second outcome $Y$\\
\midrule
$x^L=(0,\half,\half)$ & $(0,0,0)$ & $(0,1,1)$\\[2pt]
$x^H=(\half,1,\half)$ & $(0,1,\half)$ & $(1,1,\half)$\\
\bottomrule
\end{tabular}
\end{table}

The marginals are $\mu_1=\half(\delta_0+\delta_{1/2})$, $\mu_2=\half(\delta_{1/2}+\delta_1)$, $\mu_3=\delta_{1/2}$ and
\[
  \nu_1=\tfrac14(3\delta_0+\delta_1),\qquad
  \nu_2=\tfrac14(\delta_0+3\delta_1),\qquad
  \nu_3=\tfrac14(\delta_0+2\delta_{1/2}+\delta_1).
\]

\begin{proposition}\label{prop:market}
In this market $V_3=W=1$ and $\Vup_3=\frac78$.
\end{proposition}
\begin{proof}
\emph{Unrestricted value.} Both tables satisfy the martingale condition and have the stated marginals. The left table has value $\frac14\cdot3+\frac12\cdot\frac12=1$. On $[0,1]^3$ we have $c_3(y)\le 2y_1+y_3$, and $\E[2Y_1+Y_3]=1$, so $V_3=1$. The terminal outcomes $(0,0,0)\le(0,1,\half)\le(1,1,1)$ form a chain. By Lemma~\ref{lem:M}(i) this law maximizes every $\E[Y_iY_j]$ over all couplings of $\nu_i$ and $\nu_j$, hence over all two-asset models. So $W=1$.

\emph{Comonotone value.} The right table has value $\frac14(0+1+\half+2)=\frac78$. For the matching upper bound we use a dual certificate. By Lemma~\ref{lem:chain} a comonotone date-one law gives mass $\half$ to each of $x^L$ and $x^H$. Let $\psi(t)=\half\ind\{t=1\}$ and
\[
  \phi(x^L)=\tfrac14,\quad h(x^L)=(2,\half,0),\qquad \phi(x^H)=\tfrac54,\quad h(x^H)=(\tfrac32,0,1).
\]
We claim that for both rows $x$ and all $y\in\{0,1\}\times\{0,1\}\times\{0,\half,1\}$
\begin{equation}\label{eq:dual}
  \phi(x)+\psi(y_3)+h(x)\cdot(y-x)\ \ge\ c_3(y).
\end{equation}
Note that $bt\le \half b+\psi(t)$ for $b\in\{0,1\}$ and $t\in\{0,\half,1\}$. At $x^L$ the left side of \eqref{eq:dual} is $2y_1+\half y_2+\psi(y_3)$. It dominates $c_3(y)$ because $y_1(y_2+y_3)\le2y_1$ and $y_2y_3\le\half y_2+\psi(y_3)$. At $x^H$ the left side is $\frac32y_1+y_3+\psi(y_3)$. It dominates $c_3(y)$ because $y_2(y_1+y_3)\le y_1+y_3$ and $y_1y_3\le\half y_1+\psi(y_3)$. Taking expectations in \eqref{eq:dual} removes the hedge term and gives
\[
  \Vup_3\le\half\bigl(\tfrac14+\tfrac54\bigr)+\half\,\nu_3(\{1\})=\tfrac34+\tfrac18=\tfrac78. \qedhere
\]
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=3.5,>={Stealth[length=2mm]},
  start/.style={circle,fill=blue!65!black,inner sep=2.1pt},
  finish/.style={circle,draw=orange!80!black,fill=white,thick,inner sep=1.7pt},
  move/.style={->,thick,gray!60!black,shorten >=3pt,shorten <=3pt},
  lab/.style={font=\footnotesize}]
\begin{scope}
  \draw[gray!45] (0,0) rectangle (1,1);
  \draw[move] (.5,.5)--(0,0);
  \draw[move] (.5,.5)--(1,1);
  \node[finish] at (0,0) {};
  \node[finish] at (1,1) {};
  \node[circle,draw=orange!80!black,thick,inner sep=3.4pt] at (0,1) {};
  \node[start] at (0,1) {};
  \node[start] at (.5,.5) {};
  \draw[dashed,blue!65!black,shorten >=6pt,shorten <=5pt] (0,1)--(.5,.5);
  \node[lab,below right=1pt] at (.5,.5) {mass $\frac12$};
  \node[lab,above right=2pt] at (0,1) {mass $\frac12$, $y_3=\frac12$};
  \node[lab,below=3pt] at (0,0) {$y_3=0$};
  \node[lab,right=3pt] at (1,1) {$y_3=1$};
  \node[lab,below=2pt] at (.6,0) {asset 1};
  \node[lab,rotate=90] at (-.11,.5) {asset 2};
  \node[lab] at (.5,-.27) {(a) Unrestricted: $V_3=1$};
\end{scope}
\begin{scope}[xshift=2.0cm]
  \draw[gray!45] (0,0) rectangle (1,1);
  \draw[move] (0,.5)--(0,0);
  \draw[move] (0,.5)--(0,1);
  \draw[move] (.5,1)--(0,1);
  \draw[move] (.5,1)--(1,1);
  \draw[blue!65!black,thick,shorten >=4pt,shorten <=4pt] (0,.5)--(.5,1);
  \node[finish] at (0,0) {};
  \node[finish] at (0,1) {};
  \node[finish] at (1,1) {};
  \node[start] at (0,.5) {};
  \node[start] at (.5,1) {};
  \node[lab,right=4pt] at (0,.5) {$x^L$, mass $\frac12$};
  \node[lab,below=5pt,anchor=north] at (.68,.97) {$x^H$, mass $\frac12$};
  \node[lab,below=3pt] at (0,0) {$y_3=0$};
  \node[lab,above=3pt] at (0,1) {$y_3=1$ or $\frac12$};
  \node[lab,above=3pt] at (1,1) {$y_3=\frac12$};
  \node[lab,below=2pt] at (.6,0) {asset 1};
  \node[lab,rotate=90] at (-.11,.5) {asset 2};
  \node[lab] at (.5,-.27) {(b) Comonotone at date one: $\Vup_3=\frac78$};
\end{scope}
\end{tikzpicture}
\caption{The sharp market in the plane of assets 1 and 2 (horizontal and vertical). The third asset starts at $\frac12$ in every state. Filled dots are date-one states and open circles are terminal prices, each reached with conditional probability $\frac12$ along an arrow. In (a) the two date-one states are incomparable (dashed line), and the state $(0,1)$ does not move. In (b) they form a chain (solid line).}
\label{fig:market}
\end{figure}

\subsection{One strike, two strikes and the quadratic payoff}

\begin{theorem}[Dichotomy on the sharp market]\label{thm:dichotomy}
In the sharp market $V_3(C)=\Vup_3(C)$ for every basket call $C$ with nonnegative weights. Put $S=y_1+y_2+y_3$ and $C_k(y)=(S-k)_+$. Then
\[
 \begin{array}{cccc}\toprule
  \text{Payoff} & V_3(\cdot) & \Vup_3(\cdot) & \text{Gap}\\ \midrule
  C_1 & 3/4 & 3/4 & 0\\
  C_2 & 1/4 & 1/4 & 0\\
  C_1+C_2 & 1 & 7/8 & 1/8\\
  c_3 & 1 & 7/8 & 1/8\\ \bottomrule
 \end{array}
\]
\end{theorem}
\begin{proof}
Theorem~\ref{thm:call} gives the first assertion. In every model $Y_1,Y_2\in\{0,1\}$ and $Y_3\in\{0,\half,1\}$. For such $y$ both $C_1+C_2$ and $c_3$ equal $0$, $y_3$ or $1+2y_3$ according to whether $y_1+y_2$ is $0$, $1$ or $2$. So the last two rows are Proposition~\ref{prop:market}. For the same $y$ we have $C_1(y)\le y_1+y_3$ and $C_2(y)\le y_1$. The expectations of these bounds are $\frac34$ and $\frac14$, and the unrestricted model of Table~\ref{tab:free} attains both. The first assertion now gives the first two rows.
\end{proof}

No comonotone model attains both call prices, since it would give their sum the value $1$. We have not determined the largest gap of $C_1+C_2$ over all markets on the unit cube.

Integration over strikes has the same effect. For $y\in[0,1]^3$,
\[
 c_3(y)=\int_0^3(S-K)_+\dd K-\tfrac12\sum_i y_i^2 .
\]
The terminal outcomes of the unrestricted model in Table~\ref{tab:free} form a chain. By Lemmas~\ref{lem:chain} and~\ref{lem:static} this model attains the price of the call for every strike $K$, and by Theorem~\ref{thm:call} this is also the comonotone price. Integrating the comonotone call prices over $K$ and subtracting the fixed diagonal term therefore gives $\E[c_3(Y)]=1$ under this model. A single comonotone model gives at most $7/8$.

\subsection{A spread call}
\begin{proposition}[Incomparable slopes]\label{prop:spread}
Let $P(y)=(y_1+y_2-y_3-1)_+$ and $0\le\epsilon<1/2$. If each $\mu_i$ is uniform on $\{\epsilon,1-\epsilon\}$ and each $\nu_i$ is uniform on $\{0,1\}$, then $V_3(P)=1/2$ and $\Vup_3(P)=\epsilon$.
\end{proposition}
\begin{proof}
Write binary vectors as strings. On $\{0,1\}^3$ the payoff is the indicator of $110$, so its price is at most $\Prob(Y_1=1)=1/2$. Give $X$ equal mass at $(1-\epsilon,1-\epsilon,\epsilon)$ and $(\epsilon,\epsilon,1-\epsilon)$. In the first row let $Y$ be $110$ with probability $1-\epsilon$ and $001$ with probability $\epsilon$, and in the second row interchange the two probabilities. This is a martingale model with the given marginals, and $\Prob(Y=110)=1/2$.

In a comonotone model $X$ takes the values $(\epsilon,\epsilon,\epsilon)$ and $(1-\epsilon,1-\epsilon,1-\epsilon)$ with probability $1/2$ each. The conditional probability of $110$ is at most that of $Y_1=1$ in the low row and at most that of $Y_3=0$ in the high row. Both bounds equal $\epsilon$. They are attained if each row gives conditional probability $\epsilon$ to each of $110$ and $001$ and the remaining $1-2\epsilon$ to $000$ in the low row and to $111$ in the high row. The row means are correct, and the terminal marginals are uniform on $\{0,1\}$.
\end{proof}

For $\epsilon=0$ the market is static, since equal second moments force $Y_i=X_i$ almost surely. For $\epsilon>0$ every increment has variance $\epsilon(1-\epsilon)>0$. The unrestricted optimizer in the proof is the one predicted by Remark~\ref{rem:signs}, in which asset~$3$ moves against the other two. We have shown that a second kink or incomparable slopes can create a gap. We do not characterize the payoffs with zero gap.

\section{Two assets: an exchange argument}\label{sec:two}

For the product payoff with two assets the comonotone restriction costs nothing. In the irreducible case this is contained in \cite[Theorem~2.3]{HLPS}, whose proof goes through the attainment of dual optimizers. The proof below works directly on market models. For finite supports it is the one formalized in Lean. A second proof for finite supports, by linear programming duality, is given in Appendix~\ref{app:dual}.

For a law $\kappa$ on $\R^2$ with finite second moments write $\Pi(\kappa)=\int y_1y_2\,\kappa(\mathrm{d}y)$.

\begin{lemma}[Exchange]\label{lem:exchange}
Let $\kappa,\kappa'$ be laws on $\R^2$ with finite second moments and means $(p,q)$ and $(p',q')$, where $p<p'$ and $q'<q$. Then there are laws $\ell,\ell'$ on $\R^2$ with means $(p,q')$ and $(p',q)$ such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item for each coordinate, the marginals of $\ell+\ell'$ and of $\kappa+\kappa'$ agree;
\item $\Pi(\ell)+\Pi(\ell')\ge\Pi(\kappa)+\Pi(\kappa')$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{Halves.} Let $\zeta_i$ be the $i$-th marginal of $\kappa+\kappa'$, a measure of mass~$2$, and let $g_i\colon(0,2)\to\R$ be its quantile function. Let $\kappa^-$ and $\kappa^+$ be the images of Lebesgue measure on $(0,1)$ and on $(1,2)$ under $(g_1,g_2)$. These are probability laws, and $\kappa^-+\kappa^+$ is the comonotone coupling of $\zeta_1$ and $\zeta_2$. By Lemma~\ref{lem:M}(i), applied to $\frac12\zeta_1$ and $\frac12\zeta_2$,
\begin{equation}\label{eq:halves}
  \Pi(\kappa^-)+\Pi(\kappa^+)\ \ge\ \Pi(\kappa)+\Pi(\kappa').
\end{equation}
Let $(a_1,a_2)$ be the mean of $\kappa^-$. We claim $a_1\le p$ and $a_2\le q'$. Put $r=g_1(1)$. The first coordinate is at most $r$ under $\kappa^-$ and at least $r$ under $\kappa^+$. Hence
\[
  r-p\le\int(r-y_1)^+\dd\kappa\le\int(r-y_1)^+\dd(\kappa+\kappa')=\int(r-y_1)^+\dd(\kappa^-+\kappa^+)=r-a_1 .
\]
The second claim is the same with $\kappa'$ in the role of $\kappa$ and the second coordinate in the role of the first.

\emph{Weights.} By the claim, the numbers
\[
  \theta=\frac{q'-a_2}{q-q'}\ge0,\qquad \theta'=\frac{p-a_1}{p'-p}\ge0
\]
are well defined. Put $w_0=1/(1+\theta+\theta')$, $w=\theta w_0$ and $w'=\theta'w_0$, so that $w_0+w+w'=1$. A direct computation gives
\begin{equation}\label{eq:bary}
  w_0\,(a_1,a_2)+w\,(p,q)+w'\,(p',q')=(p,q').
\end{equation}
For the first coordinate, $a_1+\theta p+\theta'p'=a_1+\theta p+\theta'p+(p-a_1)=(1+\theta+\theta')p$. The second is similar.

\emph{Conclusion.} Define
\[
  \ell=w_0\kappa^-+w\kappa+w'\kappa',\qquad \ell'=w_0\kappa^++w\kappa'+w'\kappa .
\]
By \eqref{eq:bary} the mean of $\ell$ is $(p,q')$. Since $\ell+\ell'=w_0(\kappa^-+\kappa^+)+(1-w_0)(\kappa+\kappa')$, property (i) holds. In particular the means of $\ell$ and $\ell'$ add up to $(p+p',q+q')$, so $\ell'$ has mean $(p',q)$. Property (ii) follows from \eqref{eq:halves}.
\end{proof}

\begin{theorem}[Two-asset reduction]\label{thm:two}
Let $\mu_i\cx\nu_i$, $i=1,2$, be Borel probability laws on $\R$ with finite second moments. Then $W_{12}$ is attained by a model that is comonotone at date one. In particular, for every $\pi\in\Mart(\mu,\nu)$ there is $\pi'\in\Martup(\mu,\nu)$ with $\E_{\pi'}[Y_1Y_2]\ge\E_\pi[Y_1Y_2]$.
\end{theorem}
\begin{proof}
The set of $\rho\in\Mart(\mu,\nu)$ with $\E_\rho[Y_1Y_2]=W_{12}$ is nonempty and compact by Lemma~\ref{lem:exist}. Choose $\rho$ in it so that $\E_\rho[X_1X_2]$ is maximal. We show that the date-one support of $\rho$ is a chain. This proves both statements, since $\E_\pi[Y_1Y_2]\le W_{12}$.

\smallskip
\emph{Finite support.} Suppose the date-one support is not a chain. After exchanging two names there are states $x,x'$ of positive mass with $x_1<x'_1$ and $x'_2<x_2$. Let $\kappa,\kappa'$ be the conditional laws of $Y$ given $X=x$ and $X=x'$. Their means are $x$ and $x'$. Take $\ell,\ell'$ from Lemma~\ref{lem:exchange}, let $\varepsilon>0$ be the smaller of the two masses, and put
\[
  \rho'=\rho-\varepsilon\bigl(\delta_x\otimes\kappa+\delta_{x'}\otimes\kappa'\bigr)
       +\varepsilon\bigl(\delta_{x\wedge x'}\otimes\ell+\delta_{x\vee x'}\otimes\ell'\bigr).
\]
This is a nonnegative measure. The date-one marginals are unchanged because $\{x_i,x'_i\}=\{(x\wedge x')_i,(x\vee x')_i\}$ as multisets, and the terminal marginals are unchanged by (i). The new rows have means $x\wedge x'=(x_1,x'_2)$ and $x\vee x'=(x'_1,x_2)$, so $\rho'\in\Mart(\mu,\nu)$. By (ii), $\E_{\rho'}[Y_1Y_2]\ge W_{12}$, hence equality holds. But
\[
  \E_{\rho'}[X_1X_2]-\E_\rho[X_1X_2]=\varepsilon\,(x'_1-x_1)(x_2-x'_2)>0,
\]
which contradicts the choice of $\rho$.

\smallskip
\emph{Borel marginals.} Let $\lambda$ be the date-one law of $\rho$ and $x\mapsto\kappa_x$ a Borel version of the conditional law of $Y$ given $X=x$. For $\lambda$-almost every $x$ it has mean $x$ and finite second moments. We put $\kappa_x=\delta_x$ at the exceptional points, so that this holds for every $x$. Suppose $\supp\lambda$ is not a chain. Then it contains two incomparable points, and around them there are disjoint open sets $O,O'$ with $\lambda(O),\lambda(O')>0$ such that, after exchanging names if necessary, $x_1<x'_1$ and $x'_2<x_2$ for all $x\in O$ and $x'\in O'$. Let $\lambda_O,\lambda_{O'}$ be the normalized restrictions of $\lambda$. For $(x,x')\in O\times O'$ let $\ell_{x,x'},\ell'_{x,x'}$ be the laws constructed in the proof of Lemma~\ref{lem:exchange} from $\kappa_x$ and $\kappa_{x'}$. They depend measurably on $(x,x')$. Indeed, the quantile functions $g_i$ in that proof satisfy
\[
  g_i(r)\le y\iff r\le\kappa_x(\{y_i\le y\})+\kappa_{x'}(\{y_i\le y\}),
\]
so they are jointly measurable in $(r,x,x')$. The halves $\kappa^\pm$ and the weights $w_0,w,w'$ are then measurable in $(x,x')$. With $\varepsilon=\min\{\lambda(O),\lambda(O')\}$ define
\begin{align*}
  \rho'=\rho&-\varepsilon\iint\bigl(\delta_x\otimes\kappa_x+\delta_{x'}\otimes\kappa_{x'}\bigr)\,\lambda_O(\mathrm{d}x)\,\lambda_{O'}(\mathrm{d}x')\\
  &+\varepsilon\iint\bigl(\delta_{x\wedge x'}\otimes\ell_{x,x'}+\delta_{x\vee x'}\otimes\ell'_{x,x'}\bigr)\,\lambda_O(\mathrm{d}x)\,\lambda_{O'}(\mathrm{d}x') .
\end{align*}
The subtracted measure is the restriction of $\rho$ to $\{X\in O\}$ times $\varepsilon/\lambda(O)\le1$ plus the same with $O'$. Since $O$ and $O'$ are disjoint, $\rho'\ge0$. The marginals are unchanged, because this holds for the integrands at each $(x,x')$. In particular all second moments stay finite. For bounded Borel $f$ we have $\E_{\rho'}[f(X)(Y-X)]=0$, because every row that is removed or added has the correct mean. So $\rho'\in\Mart(\mu,\nu)$, and as before $\E_{\rho'}[Y_1Y_2]=W_{12}$ and
\[
  \E_{\rho'}[X_1X_2]-\E_\rho[X_1X_2]=\varepsilon\iint(x'_1-x_1)(x_2-x'_2)\,\lambda_O(\mathrm{d}x)\,\lambda_{O'}(\mathrm{d}x')>0,
\]
a contradiction.
\end{proof}

No step uses irreducibility. Marginals with atoms at the ends of their supports, frozen assets with $\mu_i=\nu_i$, and pairs that split into several irreducible components are all covered.

\section{Averaging the pair models}\label{sec:mix}

\subsection{The averaged mixture}
Let $d\ge2$. For each pair $i\ne j$ let $\pi^{ij}=\pi^{ji}$ be an optimal model for the pair that is comonotone at date one, so that $\E_{\pi^{ij}}[Y_iY_j]=W_{ij}$. It exists by Theorem~\ref{thm:two}. Let $U$ be uniform on $(0,1)$ and put $X_i=x_i(U)$ for $i=1,\dots,d$. By Lemma~\ref{lem:chain}, $(X_i,X_j)$ has the date-one law of $\pi^{ij}$. At rank $u$ let $P_{ij}(u)$ be the conditional law of the terminal price of asset $i$ in $\pi^{ij}$, given the date-one state $(x_i(u),x_j(u))$. The first index names the asset and the second its partner. Asset $i$ thus receives the $d-1$ laws $P_{ik}(u)$, $k\ne i$. All of them have mean $x_i(u)$, for almost every $u$, and
\begin{equation}\label{eq:back}
  \int_0^1P_{ik}(u)\dd u=\nu_i\qquad(k\ne i).
\end{equation}

\begin{definition}\label{def:mix}
Let $T$ be uniform on $(0,1)$ and independent of $U$. Put
\[
  \Pbar_i(u)=\frac1{d-1}\sum_{k\ne i}P_{ik}(u),\qquad Y_i=F^{-1}_{\Pbar_i(U)}(T),\qquad i=1,\dots,d .
\]
The \emph{averaged mixture} $\widehat\pi$ is the law of $(X,Y)$.
\end{definition}

The averaging is applied to the laws, before taking quantiles. Figure~\ref{fig:mix} shows the construction for three assets.

\begin{figure}[t]
\centering
\begin{tikzpicture}[>={Stealth[length=2mm]},
  law/.style={draw=blue!60!black,fill=blue!5,rounded corners=2pt,minimum width=8.5mm,minimum height=6.5mm,font=\small},
  mix/.style={draw=orange!80!black,fill=orange!8,rounded corners=2pt,minimum width=32mm,minimum height=7mm,font=\small},
  lab/.style={font=\footnotesize}]
\foreach \i/\x/\a/\b in {1/0/3/2,2/4.4/1/3,3/8.8/2/1}{
  \node[lab] at (\x,1.0) {asset \i, mean $x_{\i}(u)$};
  \node[law] (Q\i) at (\x-.75,.2) {$P_{\i\a}$};
  \node[law] (P\i) at (\x+.75,.2) {$P_{\i\b}$};
  \node[mix] (R\i) at (\x,-1.25) {$\Pbar_{\i}=\half(P_{\i\a}+P_{\i\b})$};
  \draw[->,gray!60!black] (Q\i)--(R\i);
  \draw[->,gray!60!black] (P\i)--(R\i);
}
\draw[thick,blue!60!black] (P1)--node[lab,above]{$\pi^{12}$}(Q2);
\draw[thick,blue!60!black] (P2)--node[lab,above]{$\pi^{23}$}(Q3);
\draw[thick,blue!60!black] (P3.east)--++(.45,0)--++(0,1.45)--node[lab,above]{$\pi^{31}$}($(Q1.west)+(-.45,1.45)$)--++(0,-1.45)--(Q1.west);
\node[draw,circle,inner sep=2pt,font=\small] (T) at (4.4,-2.75) {$T$};
\foreach \i in {1,2,3} \draw[->,line width=0.9pt,orange!80!black] (T)--(R\i);
\node[lab,anchor=west] at (4.75,-2.9) {one uniform variable: $Y_i=F_{\Pbar_i}^{-1}(T)$};
\end{tikzpicture}
\caption{The averaged mixture for $d=3$ at a fixed date-one rank $u$. Each optimal pair model $\pi^{ij}$ supplies a terminal law to both of its assets. The two laws at each asset are averaged, and the averages are coupled by one common uniform variable.}
\label{fig:mix}
\end{figure}

\begin{lemma}\label{lem:feasible}
The averaged mixture belongs to $\Martup(\mu,\nu)$, and
\begin{equation}\label{eq:mixvalue}
  \E_{\widehat\pi}[c_d(Y)]=\sum_{i<j}\int_0^1M\bigl(\Pbar_i(u),\Pbar_j(u)\bigr)\dd u .
\end{equation}
\end{lemma}
\begin{proof}
The conditional kernels can be chosen Borel, so $P_{ik}(u)$ is measurable in $u$. The map $(u,t)\mapsto F^{-1}_{\Pbar_i(u)}(t)$ is jointly measurable, since $F^{-1}_{\Pbar_i(u)}(t)\le y$ if and only if $t\le\Pbar_i(u)((-\infty,y])$. The date-one law is comonotone by construction. Given $U=u$ the variable $Y_i$ has law $\Pbar_i(u)$, whose mean is $x_i(u)$ for almost every $u$. So $\E[Y\mid U]=X$, and since $X$ is a function of $U$ we get $\E[Y\mid X]=X$. This holds also when $X$ is constant on an interval of ranks on which the laws $\Pbar_i(u)$ vary. By \eqref{eq:back} the terminal marginals are $\nu_i$. Given $U=u$, all the variables $Y_i$ are nondecreasing functions of the same $T$. By Lemma~\ref{lem:M}(i) the conditional expectation of $Y_iY_j$ is $M(\Pbar_i(u),\Pbar_j(u))$ for all pairs at once.
\end{proof}

\subsection{The averaging inequality}
Fix a rank $u$, outside the null set where a mean or a second moment fails, and drop it from the notation. For laws $P,Q$ with means $x_i,x_j$ write
\[
  C_{ij}(P,Q)=M(P,Q)-x_ix_j .
\]
By Lemma~\ref{lem:M}, $C_{ij}\ge0$, and $C_{ij}$ is jointly concave on laws with these means.

\begin{proposition}\label{prop:avg}
For all $i\ne j$ and almost every rank,
\begin{equation}\label{eq:avg}
  C_{ij}(\Pbar_i,\Pbar_j)\ \ge\ \frac1{d-1}\Bigl(C_{ij}(P_{ij},P_{ji})+\sum_{k\ne i,j}C_{ij}(P_{ik},P_{jk})\Bigr)
  \ \ge\ \frac1{d-1}\,C_{ij}(P_{ij},P_{ji}).
\end{equation}
Consequently, for every choice of the optimal comonotone pair models,
\begin{equation}\label{eq:loss}
  \E_{\widehat\pi}[c_d(Y)]\ \ge\ B+\frac{W-B}{d-1}.
\end{equation}
\end{proposition}
\begin{proof}
The law $\Pbar_i$ is the average of $P_{ik}$ over $k\ne i$, and $\Pbar_j$ is the average of $P_{jk}$ over $k\ne j$. Match the summand $j$ of the first average with the summand $i$ of the second, and match equal indices $k\ne i,j$ with each other. This is a bijection between two families of $d-1$ laws with equal weights, so
\[
  (\Pbar_i,\Pbar_j)=\frac1{d-1}\Bigl((P_{ij},P_{ji})+\sum_{k\ne i,j}(P_{ik},P_{jk})\Bigr).
\]
Concavity gives the first inequality in \eqref{eq:avg}, and nonnegativity gives the second.

Conditionally on its date-one state, $\pi^{ij}$ couples $P_{ij}$ and $P_{ji}$, so
\begin{equation}\label{eq:Wint}
  W_{ij}\le\int_0^1M(P_{ij},P_{ji})\dd u .
\end{equation}
Integrate \eqref{eq:avg} over $u$, sum over the pairs and use \eqref{eq:mixvalue}.
\end{proof}

Inequality \eqref{eq:avg} is a statement about two scalar laws, for one pair at a time. The couplings that prove it for different pairs need not come from a common model. The only joint object is the averaged mixture itself, and it attains all the values $M(\Pbar_i,\Pbar_j)$ simultaneously.

\begin{proof}[Proof of the bounds in Theorem~\ref{thm:general}]
The first two inequalities in \eqref{eq:chain} are \eqref{eq:easy}. By Lemma~\ref{lem:feasible} and \eqref{eq:loss},
\[
  H_d\le W-\E_{\widehat\pi}[c_d(Y)]\le W-B-\frac{W-B}{d-1}=\frac{d-2}{d-1}\,(W-B).
\]
For a pair $i\ne j$ we have $\E_{\pi^{ij}}[X_iX_j]=\int_0^1x_ix_j\dd u$. The mixed terms $\E[X_i(Y_j-X_j)]$ vanish by the martingale property, so
\begin{equation}\label{eq:cs}
  W_{ij}-\int_0^1x_ix_j\dd u=\E_{\pi^{ij}}\bigl[(Y_i-X_i)(Y_j-X_j)\bigr]\le\tau_i\tau_j
\end{equation}
by the Cauchy--Schwarz inequality. Summation gives $W-B\le S_\tau$, and $S_\tau\le S_\sigma$ because $\tau_i\le\sigma_i$.
\end{proof}

No step divides by a volatility, so assets with $\tau_i=0$ need no separate treatment.

\section{Sharpness of the scale-free constant}\label{sec:sharp}

Let $d\ge2$ and put $m=d-1$. In both families below, $m$ \emph{leaves} with prices in $[0,1]$ are combined with one further asset, whose terminal price we call $Z$ and which starts at $0$ in every state. Prices may be negative here. Separate translations of the assets and a common positive scaling move each example into the unit interval and do not change any of the ratios.

\subsection{Moving leaves}\label{sec:leaves}
Let $0<h\le1/m$, $0<p<1$, $q=1-p$ and $\lambda>0$, and put $v=hpq$. Leaf $i$ has the date-one levels $0,p,1$ with masses
\[
  (i-1)h,\qquad h,\qquad 1-ih\qquad(i=1,\dots,m),
\]
and a Bernoulli terminal law with success probability $r_i=1-ih+hp$. The last asset has the terminal law
\[
  hq\,\delta_{-\lambda p}+(1-h)\,\delta_0+hp\,\delta_{\lambda q}.
\]

\begin{proposition}\label{prop:leaves}
In this market, with $L=\sum_{i<j\le m}r_j$,
\[
  V_d=W=L+m\lambda v,\qquad \Vup_d=L+\lambda v,\qquad B=L .
\]
Hence $G_d=H_d=(d-2)\lambda v=\frac{d-2}{d-1}(W-B)$. Here $\tau_i^2=v$ for the leaves and $\tau_d^2=\sigma_d^2=\lambda^2v$, so
\begin{equation}\label{eq:leafratio}
  \frac{G_d}{S_\tau}=\frac{H_d}{S_\tau}=\frac{(m-1)\lambda}{\binom m2+m\lambda}\ \longrightarrow\ \frac{m-1}{m}=\frac{d-2}{d-1}\qquad(\lambda\to\infty).
\end{equation}
For $h=1/m$ the unrestricted value is attained by a model with $d$ paths.
\end{proposition}
\begin{proof}
\emph{Unrestricted value.} On one row of mass $h$ let all leaves start at $p$ and move together to one Bernoulli variable $A$ of parameter $p$, with $Z=\lambda(A-p)$. For each $l=1,\dots,m-1$ take one stationary row of mass $h$ with the first $l$ leaves at $1$, the other leaves at $0$, and $Z=0$. Let the remaining mass $1-mh$ be stationary with all leaves at $1$ and $Z=0$. The marginals are as stated. For instance, leaf $i$ is stationary at $1$ with mass $(m-i)h+(1-mh)=1-ih$. The terminal vectors
\[
  (0,\dots,0,-\lambda p),\qquad (1^l,0^{m-l},0)\ \ (1\le l\le m-1),\qquad(1,\dots,1,0),\qquad(1,\dots,1,\lambda q)
\]
form a chain. By Lemma~\ref{lem:M}(i) this model attains the largest value of every $\E[Y_iY_j]$ over all couplings of the terminal marginals, so $V_d=W$. Two leaves $i<j$ contribute $\min(r_i,r_j)=r_j$. A leaf and the last asset contribute $hp\cdot\lambda q=\lambda v$. If $h=1/m$ there are two paths from the first row and $m-1$ stationary ones, which makes $d$ in total.

\emph{Restricted value.} In terms of the common rank, leaf $i$ is at $0$ below $I_i=((i-1)h,ih)$, at $p$ on $I_i$ and at $1$ above. These intervals are disjoint, so in every comonotone model the events $\{X_i=p\}$ are disjoint. A leaf at $0$ or $1$ cannot move. On $\{X_i\ne p\}$ the martingale property of the last asset therefore gives $\E[Y_iZ\mid X]=X_i\E[Z\mid X]=0$. On $\{X_i=p\}$ we use $Y_iZ\le\lambda q\,\ind\{Z=\lambda q\}$. Thus
\[
  \sum_{i\le m}\E[Y_iZ]\le\lambda q\sum_{i\le m}\Prob(Z=\lambda q,\ X_i=p)\le\lambda q\cdot hp=\lambda v .
\]
The products of two leaves contribute at most $L$. Both bounds are attained if the last asset moves on a single interval $I_{i_0}$, together with leaf $i_0$ as in the first row above, and $Z=0$ elsewhere. The terminal leaves are then nested.

\emph{Remaining quantities.} For $i<j$ the product $x_ix_j$ equals $p$ on $I_j$ and $1$ above it, so its integral is $hp+1-jh=r_j$. The last asset starts at $0$. So $B=L$. The increment variances are immediate.
\end{proof}

\subsection{Nested rare events}
In the previous family $S_\sigma$ is much larger than $S_\tau$, because the leaves have large variance already at date one. The third supremum in \eqref{eq:sup} needs a different market. Let $n\ge\max\{2,m-1\}$ be real, and put
\[
  h_i=n^{-i},\qquad r=n^{-(m+1)},\qquad p_i=\frac r{h_i}\quad(i=1,\dots,m),\qquad q=1-\frac1n,\qquad z=n-1 .
\]
Leaf $i$ starts at $p_i$ with probability $h_i$ and at $0$ otherwise, and its terminal law is Bernoulli with parameter $r$. The last asset has the terminal law
\[
  h_mq\,\delta_{-1}+(1-h_m)\,\delta_0+r\,\delta_z .
\]
It has mean $0$ because $h_mq=zr$. In the comonotone date-one law the events $A_i=\{X_i=p_i\}$ are nested, $A_1\supset\dots\supset A_m$. Each leaf can use the spike $\{Z=z\}$ alone, but only one leaf can use it fully.

\begin{proposition}\label{prop:nested}
In this market, with $L=\sum_{i<j\le m}p_ih_j$,
\[
  W=L+mzr,\qquad V_d=\Vup_d=L+zr\Bigl(1+\frac{m-1}n\Bigr).
\]
Hence $G_d=0$ and $H_d=(m-1)zrq$, and
\begin{equation}\label{eq:rareratio}
  \frac{H_d}{S_\sigma}=\frac{(m-1)nq^2}{\binom m2(1-r)+mn\sqrt{q(1-r)}}\ \longrightarrow\ \frac{m-1}m=\frac{d-2}{d-1}\qquad(n\to\infty).
\end{equation}
\end{proposition}
\begin{proof}
\emph{Pair prices.} A leaf vanishes at date two unless it is active. For two leaves $i<j$ in any model, whatever its date-one law,
\begin{equation}\label{eq:leafpair}
  \E[Y_iY_j]\le\E[Y_i\ind_{A_i\cap A_j}]=p_i\Prob(A_i\cap A_j)\le p_ih_j ,
\end{equation}
and nested rows with conditional quantiles attain $p_ih_j$, since $p_i<p_j$. For leaf $i$ and the last asset, $Y_iZ\le z\ind\{Z=z\}$ gives at most $zr$. This is attained by putting the whole spike on the successes of leaf $i$ in its high row and the whole mass $h_mq$ at $-1$ in the same row. It fits because $h_i-r\ge h_m-r=h_mq$.

\emph{Upper bound for every model.} Consider an outcome with at least one active leaf, and let $k$ be the largest active index. We use $Y_kZ\le z\ind\{Z=z\}$ for this leaf and $Y_iZ\le zY_i$ for the active leaves $i<k$. If no leaf is active, all products vanish. Taking expectations,
\[
  \sum_{i\le m}\E[Y_iZ]\le zr+z\sum_{i<m}p_i\,\Prob\Bigl(\bigcup_{k>i}A_k\Bigr)
  \le zr+z\sum_{i<m}p_ih_{i+1}+\sum_{\substack{i,k\\ i+1<k\le m}}zp_i\,\Prob(A_k\setminus A_{i+1}).
\]
Since $zp_i\le np_i=p_{i+1}$, each term of the last double sum is at most $p_{i+1}\Prob(A_k\setminus A_{i+1})$. By \eqref{eq:leafpair} the pair of leaves $(i+1,k)$ falls short of its maximum $p_{i+1}h_k$ by at least this amount. Different index pairs $(i,k)$ correspond to different pairs of leaves. So the total payoff is at most $L+zr+z\sum_{i<m}p_ih_{i+1}$, and $p_ih_{i+1}=r/n$.

\emph{Attainment by a comonotone model.} Put $h_{m+1}=0$, $p_0=0$, $A_{m+1}=\varnothing$ and $\Delta_k=h_k-h_{k+1}$. We choose numbers $b_k\in[p_{k-1},p_k]$ with $\sum_{k\le m}\Delta_kb_k=r$. This is possible because
\[
  \sum_{k\le m}\Delta_kp_{k-1}\le\sum_{2\le k\le m}h_kp_{k-1}=\frac{(m-1)r}{n}\le r,\qquad \sum_{k\le m}\Delta_kp_k\ge h_mp_m=r .
\]
On the band $A_k\setminus A_{k+1}$ give $Z$ the conditional probabilities $zb_k$, $1-nb_k$, $b_k$ at $-1,0,z$, and put $Z=0$ outside $A_1$. These are probabilities since $nb_k\le np_k\le1$. The conditional mean is $0$, and the terminal law is correct because $zr=h_mq$. Couple $Z$ and the leaves by common conditional quantiles. On the band $k$ the successes of the leaves $i<k$ lie in the spike because $p_i\le p_{k-1}\le b_k$. The spike lies in the successes of leaf $k$. These avoid the mass at $-1$, because $p_k+zb_k\le np_k\le1$. So
\[
  \sum_{i\le m}\E[Y_iZ]=z\sum_{k\le m}\Delta_k\Bigl(b_k+\sum_{i<k}p_i\Bigr)=zr+z\sum_{i<m}p_ih_{i+1},
\]
and all pairs of leaves attain $p_ih_j$. The upper bound is attained.

\emph{Ratio.} We have $H_d=mzr-zr(1+\frac{m-1}n)=(m-1)zrq$ with $z=nq$. The terminal variances are $r(1-r)$ for the leaves and $h_mq+rz^2=rz(1+z)=n^2rq$ for the last asset. Dividing by $r$ gives \eqref{eq:rareratio}.
\end{proof}

The two families separate two effects. With moving leaves the unrestricted model attains every pair price and the comonotone model does not. With nested rare events the pair prices themselves are incompatible, although the reduction to one factor is exact. The high rows have to be nested. If all leaves have the same binary initial and terminal laws, their high rows coincide in rank. One optimal comonotone model for a leaf and the last asset, copied to every leaf, then attains all pair prices, and both gaps vanish.

\subsection{Attainment}
\begin{proof}[Proof of the remaining claims of Theorem~\ref{thm:general}]
By \eqref{eq:chain} the three suprema in \eqref{eq:sup} are at most $\frac{d-2}{d-1}$. Proposition~\ref{prop:leaves} gives equality for the first two and the market with $G_d=H_d=\frac{d-2}{d-1}(W-B)$. Proposition~\ref{prop:nested} gives equality for the third.

Let $d\ge3$. Suppose first that $H_d=\frac{d-2}{d-1}S_\sigma>0$. Then $S_\tau=S_\sigma$, so $\tau_i\tau_j=\sigma_i\sigma_j$ for every pair. At least two of the $\sigma_i$ are positive, hence $\tau_i=\sigma_i$ whenever $\sigma_i>0$, and all date-one prices are constant. The common quantile vector of the terminal laws is then a comonotone model that attains every pair price. So $H_d=0$, a contradiction.

Suppose now that $G_d=\frac{d-2}{d-1}S_\tau>0$. Then $V_d=W$ and $W-B=S_\tau$, so by \eqref{eq:cs} there is equality $W_{ij}=\int x_ix_j\dd u+\tau_i\tau_j$ for every pair. Let $\pi$ be an unrestricted optimizer. Since $V_d=W$, it attains every pair price, and
\[
  W_{ij}=\E_\pi[Y_iY_j]=\E_\pi[X_iX_j]+\E_\pi\bigl[(Y_i-X_i)(Y_j-X_j)\bigr].
\]
The two terms on the right are at most $\int x_ix_j\dd u$ and $\tau_i\tau_j$, so both bounds are attained. In particular $(X_i,X_j)$ maximizes $\E[X_iX_j]$ among couplings of $\mu_i$ and $\mu_j$. Its support is a chain, because exchanging equal small masses between neighborhoods of two incomparable points would increase this expectation. If all pairs of coordinates have chain supports, so does $X$. Thus $\pi$ is comonotone at date one and $G_d=0$, a contradiction.
\end{proof}

\begin{remark}\label{rem:attain}
We do not know whether $\sup H_d/S_\tau$ is attained for $d\ge3$. Equality would force $W-\E_{\widehat\pi}[c_d(Y)]=\frac{d-2}{d-1}(W-B)$ for every choice of optimal comonotone pair models. All terms discarded in \eqref{eq:avg} would then vanish at almost every rank.
\end{remark}

\section{Loss on triples of assets}\label{sec:three-range}

\subsection{The loss of the averaged mixture, triple by triple}\label{sec:triples}
Suppose now that all prices lie in $[0,1]$. The proof of Theorem~\ref{thm:general} used only the last term of \eqref{eq:avg}. Here we keep the others. For a set $\mathcal T$ of three assets and a rank $u$ put
\begin{equation}\label{eq:Lambda}
  \Lambda_{\mathcal T}(u)=\sum_{\{i,j\}\subset\mathcal T}\bigl[M(P_{ij},P_{ji})-M(P_{ik},P_{jk})\bigr],\qquad \{k\}=\mathcal T\setminus\{i,j\}.
\end{equation}

\begin{proposition}\label{prop:mix}
Let $d\ge3$. For every choice of the optimal comonotone pair models,
\begin{equation}\label{eq:tripleloss}
  H_d\ \le\ W-\E_{\widehat\pi}[c_d(Y)]\ \le\ \frac1{d-1}\sum_{|\mathcal T|=3}\int_0^1\Lambda_{\mathcal T}(u)\dd u .
\end{equation}
\end{proposition}
\begin{proof}
By \eqref{eq:Wint}, \eqref{eq:mixvalue} and the first inequality in \eqref{eq:avg},
\[
  W-\E_{\widehat\pi}[c_d(Y)]\le\sum_{i<j}\int_0^1\Bigl(M(P_{ij},P_{ji})-\frac1{d-1}\Bigl[M(P_{ij},P_{ji})+\sum_{k\ne i,j}M(P_{ik},P_{jk})\Bigr]\Bigr)\dd u .
\]
The term $M(P_{ij},P_{ji})$ has the coefficient $\frac{d-2}{d-1}$, and the pair $\{i,j\}$ lies in exactly $d-2$ triples. Each term $M(P_{ik},P_{jk})$ belongs to the single triple $\{i,j,k\}$. So the right side is the right side of \eqref{eq:tripleloss}.
\end{proof}

It remains to show that $\Lambda_{\mathcal T}\le\frac14$ at almost every rank. Take $\mathcal T=\{1,2,3\}$, and read its indices cyclically, $1\to2\to3\to1$. Fix $u$ and let $T_1,T_2,T_3$ be independent and uniform on $(0,1)$. Put
\begin{equation}\label{eq:aux}
  \xi_i=s_{P_{i,i+1}}(T_i),\qquad \eta_i=s_{P_{i,i-1}}(T_i).
\end{equation}
Then $\E\xi_i=\int_0^1s_{P_{i,i+1}}(t)\dd t=x_i(u)$, and likewise $\E\eta_i=x_i(u)$. For the pair $\{i,i+1\}$ the third asset is $i-1$, which is also $(i+1)+1$. So its two terms in \eqref{eq:Lambda} are $M(P_{i,i+1},P_{i+1,i})$ and $M(P_{i,i-1},P_{i+1,i+2})$. Each of them involves two different assets, whose thresholds are independent. Formula \eqref{eq:Munit} gives
\begin{equation}\label{eq:SS}
  \Lambda_{\mathcal T}=\sum_i\E\bigl[\min(\xi_i,\eta_{i+1})-\min(\eta_i,\xi_{i+1})\bigr].
\end{equation}

\section{The scalar inequality}\label{sec:scalar}

\begin{lemma}\label{lem:scalar}
Let $(\xi_i,\eta_i)$, $i=1,2,3$, be independent pairs of random variables with finitely many values in $[0,1]$ and $\E\xi_i=\E\eta_i$ for each $i$. Then
\begin{equation}\label{eq:scalar}
  \Lambda:=\sum_{i}\E\bigl[\min(\xi_i,\eta_{i+1})-\min(\eta_i,\xi_{i+1})\bigr]\ \le\ \tfrac14 .
\end{equation}
The constant $\frac14$ is optimal.
\end{lemma}

\begin{proof}[Proof of optimality]
Take $\xi=(\half,\half,1)$ constant, $\eta_1$ uniform on $\{0,1\}$, $\eta_2=\half$ and $\eta_3=1$. The three positive terms of $\Lambda$ are $\half,\half,\half$. The three negative terms are $\E\min(\eta_1,\half)=\frac14$, $\min(\half,1)=\half$ and $\min(1,\half)=\half$. So $\Lambda=\frac32-\frac54=\frac14$.
\end{proof}

We now prove the inequality. Note that $\Lambda$ depends only on the six separate laws of the $\xi_i$ and $\eta_i$, which we call the \emph{slots}.

\subsection{Reduction to one deterministic slot per asset}
Fix the laws at two of the assets and consider the third, say asset $i$. Allow the laws of $\xi_i$ and $\eta_i$ to vary over probability vectors on their present finite supports, subject to $\E\xi_i=\E\eta_i$. The common mean is free. These pairs form a nonempty compact polytope on which $\Lambda$ is linear, so $\Lambda$ has a maximizer that is an extreme point. The polytope is cut out of the nonnegative orthant by three linear equations, two normalizations and one equality of means. An extreme point therefore has at most three positive entries, and each of the two laws needs at least one. So one of the two laws is a point mass. Passing to this extreme point does not decrease $\Lambda$. Repeating this at each asset, we may assume that every asset has a deterministic slot. If both slots of an asset are deterministic we designate one of them.

Besides cyclic rotation, two symmetries will be used. First, $\Lambda$ is unchanged if every slot $s$ is replaced by $1-s$, because $\min(1-s,1-t)=1-s-t+\min(s,t)$ and each slot occurs once with each sign. Second, $\Lambda$ is unchanged if we reverse the cyclic order and exchange the roles of $\xi$ and $\eta$.

\subsection{Case I: the deterministic slots are on the same side}
By the second symmetry let $\xi_1,\xi_2,\xi_3$ be the deterministic slots. After a cyclic rotation and, if needed, complementation, their values in cyclic order are $\alpha\le\beta\le\gamma$. (Complementation reverses the order of the values and so covers the opposite cyclic orientation.) Let $Z_\alpha,Z_\beta,Z_\gamma$ be the other slots of the same assets, with means $\alpha,\beta,\gamma$. If $\gamma=0$ or $\alpha=1$, all slots are equal and $\Lambda=0$. Otherwise
\begin{align*}
  \Lambda={}&\E[\min(Z_\alpha,\gamma)-\min(Z_\alpha,\beta)]-\E[\min(Z_\beta,\gamma)-\min(Z_\beta,\alpha)]+\E[\min(Z_\gamma,\beta)-\min(Z_\gamma,\alpha)]\\
  \le{}&\frac{\alpha(\gamma-\beta)}{\gamma}-\frac{(\beta-\alpha)(\gamma-\alpha)}{1-\alpha}+(\beta-\alpha)
  =\frac{\alpha(\gamma-\beta)}{\gamma}+\frac{(\beta-\alpha)(1-\gamma)}{1-\alpha}.
\end{align*}
The three bounds follow by taking expectations in the pointwise inequalities, valid for $t\in[0,1]$,
\begin{gather*}
  \min(t,\gamma)-\min(t,\beta)\le\frac{t(\gamma-\beta)}{\gamma},\qquad
  \min(t,\gamma)-\min(t,\alpha)\ge\frac{(t-\alpha)(\gamma-\alpha)}{1-\alpha},\\
  \min(t,\beta)-\min(t,\alpha)\le\beta-\alpha .
\end{gather*}
The final expression is affine in $\beta\in[\alpha,\gamma]$, so it is at most the larger of its endpoint values. These are
\[
  \frac{\alpha(\gamma-\alpha)}{\gamma}\le\frac{\gamma}{4}\quad(\beta=\alpha),\qquad
  \frac{(\gamma-\alpha)(1-\gamma)}{1-\alpha}\le\frac{1-\alpha}{4}\quad(\beta=\gamma).
\]

\subsection{Case II: the deterministic slots are on both sides}
Going round the cycle, there is an index $i$ for which $\xi_i$ and $\eta_{i+1}$ are the designated deterministic slots. We name the values of the deterministic slots $\alpha,\beta,\gamma$ and the other slots of the same assets $Z_\alpha,Z_\beta,Z_\gamma$, as follows. The value $\gamma$ belongs to asset $i+2$. If its deterministic slot is $\eta_{i+2}$, let $\alpha=\xi_i$ and $\beta=\eta_{i+1}$. If it is $\xi_{i+2}$, let $\alpha=\eta_{i+1}$ and $\beta=\xi_i$. In both cases the terms of $\Lambda$ with a plus sign are the pairs $(\alpha,\beta),(Z_\beta,\gamma),(Z_\gamma,Z_\alpha)$, and those with a minus sign are $(Z_\alpha,Z_\beta),(\beta,Z_\gamma),(\gamma,\alpha)$. The means of $Z_\alpha,Z_\beta,Z_\gamma$ are $\alpha,\beta,\gamma$. Complementation preserves this pattern, so we may assume $\beta\le\gamma$. Put $\Delta=\gamma-\beta$.

The slot $Z_\alpha$ is independent of $Z_\beta$ and of $Z_\gamma$. Conditioning on $Z_\alpha$ gives
\begin{equation}\label{eq:H}
\begin{gathered}
  \Lambda=\min(\alpha,\beta)-\min(\alpha,\gamma)+\E[\Phi(Z_\alpha)],\\
  \Phi(z)=\int_z^{\gamma}\Prob(Z_\beta>t)\dd t-\int_z^{\beta}\Prob(Z_\gamma>t)\dd t ,
\end{gathered}
\end{equation}
with oriented integrals. Indeed $\Phi(z)=\E[\min(Z_\beta,\gamma)-\min(Z_\beta,z)]+\E[\min(Z_\gamma,z)-\min(Z_\gamma,\beta)]$. The main step is the affine bound
\begin{equation}\label{eq:box}
  \Phi(z)-\Delta(z-\beta)\le\tfrac14\qquad\text{for all }z\in[0,1].
\end{equation}

If $\gamma=0$, then $\beta=0$, both tails vanish and \eqref{eq:box} holds. Let $\gamma>0$. We use that $t\mapsto\Prob(Z_\beta>t)$ and $t\mapsto\Prob(Z_\gamma>t)$ are nonincreasing with integrals $\beta$ and $\gamma$ over $[0,1]$. Where an interval below has length zero, its integral is zero and the stated bound is trivial.

\smallskip
\emph{Range $0\le z\le\beta$.} If $z=1$, then $\beta=\gamma=1$ and the left side of \eqref{eq:box} is $0$. Let $z<1$. The average of $\Prob(Z_\beta>t)$ over $[z,\gamma]$ is at most its average over $[0,\gamma]$, which is at most $\beta/\gamma$. The average of $\Prob(Z_\gamma>t)$ over $[z,\beta]$ is at least its average over $[z,1]$, which is at least $(\gamma-z)/(1-z)$. Hence
\[
  \Phi(z)\le\frac{\beta(\gamma-z)}{\gamma}-\frac{(\beta-z)(\gamma-z)}{1-z}\le\beta(1-\gamma)+\Delta z .
\]
The second inequality holds because the right side minus the middle expression equals
\[
  \frac{\beta(1-\gamma)^2z}{\gamma}+\frac{(1-\beta)(1-\gamma)z^2}{1-z}\ge0 .
\]
Subtracting $\Delta(z-\beta)$ leaves at most $\beta(1-\gamma)+\Delta\beta=\beta(1-\beta)\le\frac14$.

\smallskip
\emph{Range $\beta\le z\le\gamma$.} The same bound on the first integral and $\Prob(Z_\gamma>t)\le1$ give
\[
  \Phi(z)\le\frac{\beta(\gamma-z)}{\gamma}+z-\beta=\frac{\Delta z}{\gamma}.
\]
The function $\Delta z/\gamma-\Delta(z-\beta)$ is nondecreasing in $z$, and at $z=\gamma$ it equals $\Delta(1-\Delta)\le\frac14$.

\smallskip
\emph{Range $\gamma\le z\le1$.} Here $z>0$ because $\gamma>0$. The first oriented integral is nonpositive. The average of $\Prob(Z_\gamma>t)$ over $[\beta,z]$ is at most its average over $[0,z]$, which is at most $\gamma/z$. So
\[
  \Phi(z)-\Delta(z-\beta)\le(z-\beta)\Bigl(\frac{\gamma}{z}-\gamma+\beta\Bigr)
  =(z-\beta)\Bigl(\beta+\frac{\gamma(1-z)}{z}\Bigr)\le(z-\beta)(1-z+\beta)\le\tfrac14 .
\]
This proves \eqref{eq:box}.

\smallskip
Taking expectations in \eqref{eq:box} at $z=Z_\alpha$ and using $\E Z_\alpha=\alpha$, we get from \eqref{eq:H}
\[
  \Lambda\le\tfrac14+\Delta(\alpha-\beta)-\bigl[\min(\alpha,\gamma)-\min(\alpha,\beta)\bigr].
\]
The correction to $\frac14$ is never positive. For $\alpha\le\beta$ it equals $\Delta(\alpha-\beta)$. For $\beta\le\alpha\le\gamma$ it equals $(\Delta-1)(\alpha-\beta)$. For $\alpha\ge\gamma$ it equals $\Delta(\alpha-\beta-1)$. This completes the proof of Lemma~\ref{lem:scalar}. \qed

\subsection{Arbitrary laws on the unit interval}\label{sec:borel}

\begin{corollary}\label{cor:borel}
Lemma~\ref{lem:scalar} holds for all $[0,1]$-valued random variables.
\end{corollary}
\begin{proof}
Let $n\ge1$. Replace each value $s\in[0,1]$ of a slot by a random value in $\{0,\frac1n,\dots,1\}$: with $k=\lfloor ns\rfloor$, choose $\frac{k+1}{n}$ with probability $ns-k$ and $\frac kn$ otherwise, using randomizations that are independent of each other and of all slots. This keeps the means, the independence across assets and the range $[0,1]$, and it moves each slot by at most $\frac1n$. Since $|\min(s,t)-\min(s',t')|\le\max(|s-s'|,|t-t'|)$, each of the six terms of $\Lambda$ changes by at most $\frac1n$. The new variables take finitely many values, so $\Lambda\le\frac14+\frac6n$. Let $n\to\infty$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:main}, upper bounds and the case \texorpdfstring{$d=3$}{d=3}}\label{sec:proofmain}
\emph{Scaling.} Write $Y_i=a_i+RY_i'$ with $Y_i'\in[0,1]$. Then
\[
  c_d(Y)=c_d(a_1,\dots,a_d)+R\sum_i Y_i'\sum_{j\ne i}a_j+R^2c_d(Y').
\]
The means of the $Y_i'$ are fixed by the marginals, so the first two terms are the same for every market model. The same expansion applies to each $Y_iY_j$, and the pair expansions add up to this one. So $G_d$ and $H_d$ are $R^2$ times the gaps of the rescaled market, and we may assume that all marginals are on $[0,1]$.

\emph{Upper bounds.} The inequalities $\Vup_d\le V_d\le W$ are \eqref{eq:easy}. For $d=2$ we have $H_2=0$ by Theorem~\ref{thm:two}. Let $d\ge3$. By \eqref{eq:SS} and Corollary~\ref{cor:borel}, $\Lambda_{\mathcal T}\le\frac14$ for every triple and almost every rank. Proposition~\ref{prop:mix} gives
\[
  H_d\le\frac1{d-1}\binom d3\frac14=\frac{d(d-2)}{24}.
\]
For $d=3$ this is $\frac18$, and Proposition~\ref{prop:market} supplies the market that attains it. The lower bound in \eqref{eq:cube} is proved in Section~\ref{sec:cube}. \qed

\begin{remark}[Both constants are used up]\label{rem:tight}
In the market of Section~\ref{sec:market} we have $H_3=\frac18$. So by \eqref{eq:tripleloss} and Lemma~\ref{lem:scalar}, for every choice of optimal comonotone pair models, $\Lambda_{\mathcal T}=\frac14$ at almost every rank. Lemma~\ref{lem:scalar} is thus sharp on the variables that arise from actual markets, and no improvement of the scalar bound can improve the constant for three assets.
\end{remark}

\section{Many assets on the unit interval}\label{sec:cube}

\subsection{A lower bound with copies}
We complete the proof of Theorem~\ref{thm:main}. Take the market of Section~\ref{sec:leaves} with two leaves, $h=p=\half$ and $\lambda=1$, so that $v=\frac18$. Its last asset takes values in $[-\half,\half]$, and we translate it by $\half$ at both dates. All prices are then in $[0,1]$. For integers $k\ge0$ and $b=d-2k\ge0$ form a market of $d$ assets from $k$ copies of each leaf and $b$ copies of the last asset. In computing the gaps we may use the centered version of the last asset again.

If all copies are identical, the unrestricted optimizer of Proposition~\ref{prop:leaves} attains every pair price, so $V_d=W$. In a comonotone model the $k$ copies of leaf $i$ can move only when they start at $p$, and this happens on disjoint events for the two leaves. As in the proof of Proposition~\ref{prop:leaves}, the products of one copy of the last asset with all the leaves add up to at most $kv$, while the pair prices add up to $2kv$. Identical copies of the restricted optimizer attain this bound for all $b$ copies simultaneously, and they attain the pair prices of any two leaves and of any two copies of the last asset. Hence
\begin{equation}\label{eq:copies}
  G_d=H_d=\frac{kb}{8}=\frac{k(d-2k)}{8}.
\end{equation}
The largest value of $k(d-2k)$ over integers $0\le k\le d/2$ is $\lfloor d^2/8\rfloor$. It is attained at an integer nearest to $d/4$. This proves the lower bound in \eqref{eq:cube} and completes the proof of Theorem~\ref{thm:main}. \qed

Table~\ref{tab:cube} lists the first values.

\begin{table}[ht]
\caption{The sharp scale-free constant and the bounds \eqref{eq:cube} on the unit interval.}
\label{tab:cube}
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}cccc@{}}
\toprule
$d$ & $\frac{d-2}{d-1}$ & Lower bound for $D_d$ and $E_d$ & Upper bound for $D_d$ and $E_d$\\
\midrule
$2$ & $0$ & $0$ & $0$\\
$3$ & $1/2$ & $1/8$ & $1/8$\\
$4$ & $2/3$ & $1/4$ & $1/3$\\
$5$ & $3/4$ & $3/8$ & $5/8$\\
$6$ & $4/5$ & $1/2$ & $1$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Quadratic growth}
\begin{proposition}\label{prop:growth}
The limits of $D_d/d^2$ and $E_d/d^2$ as $d\to\infty$ exist. Each equals the supremum of its sequence over $d\ge2$ and lies in $[\frac1{64},\frac1{24}]$.
\end{proposition}
\begin{proof}
Take a market with $n$ assets on $[0,1]$ and replace every asset by $l$ copies with the same marginals. In any model of the new market, choose one copy of each asset. This gives a model of the original market, and it is comonotone at date one if the large model is. The products of copies of different assets sum to $l^2$ times the average of $c_n$ over all such choices. So they contribute at most $l^2V_n$, or $l^2\Vup_n$ in the restricted problem. The product of two copies of asset $i$ has expectation at most the second moment of $\nu_i$. Identical copies of an optimizer attain both bounds. The same holds for the pair prices. So both gaps are multiplied by $l^2$. Adding assets with constant price $0$ does not change the gaps. It follows that $D_d\ge l^2D_n$ and $E_d\ge l^2E_n$ for $d\ge nl$. With $l=\lfloor d/n\rfloor$ and $d\to\infty$ we get $\liminf D_d/d^2\ge D_n/n^2$ for every $n$, and similarly for $E_d$. So both limits exist and equal the suprema. The bounds follow from \eqref{eq:cube}.
\end{proof}

We do not know whether the two limits agree.

\section{Three paths}\label{sec:three}

In this section $d=3$. We prove Theorem~\ref{thm:three} and the remaining entries of Table~\ref{tab:constants}.

\subsection{A scaled market}\label{sec:scaled}
Multiply the third asset of the market in Section~\ref{sec:market} by $\lambda>0$ at both dates. Up to translation and the order of the assets this is the market of Section~\ref{sec:leaves} with $m=2$ and $h=p=\half$. By Proposition~\ref{prop:leaves} with $hpq=\frac18$ we have $G_3=H_3=\lambda/8$. The unrestricted optimizer in Table~\ref{tab:free} has three paths. The terminal variances are $\frac3{16},\frac3{16},\frac{\lambda^2}8$ and the increment variances are $\frac18,\frac18,\frac{\lambda^2}8$. Hence
\begin{equation}\label{eq:scaled}
  \frac{G_3}{S_\sigma}=\frac{2\lambda}{3+2\sqrt6\,\lambda},\qquad
  \frac{G_3}{S_\tau}=\frac{\lambda}{1+2\lambda},\qquad
  \frac{G_3}{Q_\sigma}=\frac{\lambda}{3+\lambda^2},\qquad
  \frac{G_3}{Q_\tau}=\frac{\lambda}{2+\lambda^2}.
\end{equation}
The first two ratios increase to $1/\sqrt6$ and $\half$ as $\lambda\to\infty$. The other two have the maxima $1/\sqrt{12}$ at $\lambda=\sqrt3$ and $1/\sqrt8$ at $\lambda=\sqrt2$. This shows that the constants in Theorem~\ref{thm:three} cannot be improved, and that those for $Q_\sigma$ and $Q_\tau$ are attained. It also gives the lower ends of the intervals for $G_3$ in Table~\ref{tab:constants}. The upper ends follow from Theorem~\ref{thm:general} and $S_\sigma\le Q_\sigma$, $S_\tau\le Q_\tau$.

\subsection{Reduction to two rows}
We prove the upper bounds under a weaker hypothesis. Suppose that some model $\pi\in\Mart(\mu,\nu)$ has at most three paths, and that the outcomes $Y$ within each date-one state form a chain. An unrestricted optimizer with at most three paths has this property. Otherwise two incomparable outcomes $y,y'$ of one state could be replaced, on equal small masses, by $y\wedge y'$ and $y\vee y'$. This keeps all marginals and the row mean and increases $\E[c_3(Y)]$ strictly.

If there is only one date-one state, all date-one prices are constant, and the common quantile vector of the terminal laws attains every pair price. If every state has only one outcome, then $Y=X$, every asset is frozen, and the comonotone model attains every pair price. In both cases $H_3=0$. In the remaining case one row of mass $h$ branches into two outcomes with conditional probabilities $1-p$ and $p$, where $0<h,p<1$, and the other row has mass $1-h$ and is stationary.

If some coordinate is constant on the branching row, that asset is frozen. Take an optimal comonotone model for the other two assets and attach the frozen asset by its date-one rank, drawing the other terminal prices given their own date-one state. By the martingale property both products with the frozen asset have the expectation $\int x_ix_j\dd u$, which is also their pair price. So $H_3=0$ again. We may therefore assume that the two outcomes differ in every coordinate.

Translate the lower outcome to $0$, and write the upper outcome as $(L_1,L_2,L_3)$ with $L_i>0$. The branching row has mean $(pL_1,pL_2,pL_3)$. Write the stationary outcome as $(z_1L_1,z_2L_2,z_3L_3)$, and let $v_i$ be $z_i$ clipped to $[0,1]$. Put $\varrho=p(1-p)$. Then
\begin{equation}\label{eq:vars}
  \tau_i^2=h\varrho L_i^2,\qquad \sigma_i^2=hL_i^2\bigl[\varrho+(1-h)(z_i-p)^2\bigr].
\end{equation}

\begin{lemma}[Clipping]\label{lem:clip}
Replacing $z_i$ by $v_i$ for all $i$ does not change $H_3$.
\end{lemma}
\begin{proof}
We change one coordinate at a time. Let $z_i<0$. Then $z_iL_i$ is the lowest date-one price and the lowest terminal price of asset $i$, and both have mass $1-h$. The martingale property forces asset $i$ to stay at $z_iL_i$ when it starts there, and this uses the entire terminal mass at that value. After clipping, the lowest date-one price is $0$, which is again the lowest terminal price, so the asset is again forced to stay. Shifting $X_i$ and $Y_i$ together by $-z_iL_i$ on the event $\{X_i=z_iL_i\}$ is therefore a bijection between the models of the two markets. It preserves comonotonicity in both directions because the order of the two levels of $X_i$ is unchanged. For $j\ne i$ the expected product of assets $i$ and $j$ changes by
\[
  -z_iL_i\,\E[Y_j\ind\{X_i=z_iL_i\}]=-z_iL_i\,\E[X_j\ind\{X_i=z_iL_i\}] .
\]
In comonotone models the date-one law is fixed, so this number is the same for the restricted three-asset problem and for the restricted pair problem. By Theorem~\ref{thm:two} the latter has value $W_{ij}$. So the changes cancel in $H_3$. The case $z_i>1$ is symmetric.
\end{proof}

Clipping leaves $\tau_i$ unchanged and does not increase $\sigma_i$. In the clipped market the three outcomes $0$, $(v_1L_1,v_2L_2,v_3L_3)$ and $(L_1,L_2,L_3)$ form a chain, so the clipped version of $\pi$ attains every pair price by Lemma~\ref{lem:M}(i).

Suppose that the two date-one states of $\pi$ are comparable. Clipping keeps them comparable, since it preserves the sign of every $z_i-p$. The clipped version of $\pi$ is then a comonotone model that attains every pair price, so the clipped market has $H_3=0$. By Lemma~\ref{lem:clip} the original market has $H_3=0$ as well.

There remains the case of crossing states, where $p$ lies strictly between the smallest and the largest $z_i$. A reversal of the sign of all three assets at both dates preserves the payoff and all gaps, and after a translation it replaces $p$ and $z_i$ by $1-p$ and $1-z_i$. So we may permute the assets and assume
\begin{equation}\label{eq:order}
  0\le v_1<p\le v_2\le v_3\le1,\qquad p<v_3 .
\end{equation}

\subsection{A rearrangement of the two rows}
\begin{lemma}\label{lem:rearr}
Assume \eqref{eq:order} and put $\delta=p-v_1$, $\varepsilon=v_3-p$ and $h_*=\min\{h,1-h\}$. Then
\begin{equation}\label{eq:rearr}
  H_3\le h_*L_2\,\frac{\delta(v_3-v_2)}{v_3-v_1}\,\min\bigl\{v_1L_1+v_3L_3,\ (1-v_1)L_1+(1-v_3)L_3\bigr\}.
\end{equation}
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:clip} we may assume $z_i=v_i$. If $v_2=1$, then $v_3=1$ and the construction below applies with $\beta_2=k$. Match mass $h_*$ of the branching row with mass $h_*$ of the stationary row, and leave the surplus of the longer row unchanged. Replace the matched part by two rows of mass $h_*$ whose date-one states are the meet and the join of the two original states. The state of the surplus lies between them, so the new date-one support is a chain, and the date-one marginals are unchanged.

Measure asset $i$ in units of $L_i$. Together the two new rows must carry, for asset $i$ and per unit of $h_*$, the masses $1-p,\,1,\,p$ at the labels $0,\,v_i,\,1$. Give the lower row the masses $\alpha_i,\beta_i,\gamma_i$ at these labels, where
\[
  k=\frac{p-v_1}{v_3-v_1},\qquad \beta_1=\beta_3=k,\qquad \gamma_i=\min(p,v_i)-v_i\beta_i,\qquad \alpha_i=1-\beta_i-\gamma_i ,
\]
and give the rest to the upper row. The lower row then has mean $\min(p,v_i)$ and the upper row $\max(p,v_i)$. The outer assets have the common values $\gamma_1=\gamma_3=v_1(1-k)$ and $\alpha_1=\alpha_3=(1-v_1)(1-k)$. We have $0\le\gamma_1\le p$, and $\alpha_1\le1-p$ is equivalent to $(p-v_1)(v_3-1)\le0$. For the middle asset take one of
\[
  \beta_2=\frac{kv_3}{v_2}\qquad\text{or}\qquad \beta_2=\frac{k(1-v_3)}{1-v_2}.
\]
With the first choice $\gamma_2=\gamma_1$ and $\beta_2=(p-\gamma_1)/v_2\le(p-\gamma_1)/p\le1-\gamma_1$, so $\alpha_2\ge0$, and $\alpha_2\le\alpha_1$ because $\beta_2\ge k$. With the second choice $\alpha_2=\alpha_1$ and $0\le\beta_2\le k$, so $\gamma_1\le\gamma_2\le p$. In both cases the masses in both rows are nonnegative.

Couple the three assets by common quantiles in each of the two rows, with coinciding labels kept apart in the order $0,v_i,1$. We compare the products with those of the two original rows. Per unit of $h_*$ and after division by $L_iL_j$, the loss for the pair $i,j$ is
\begin{equation}\label{eq:pairloss}
  v_iv_j\,|\alpha_i-\alpha_j|+(1-v_i)(1-v_j)\,|\gamma_i-\gamma_j| .
\end{equation}
To see this, write the unit price of asset $i$ as $v_i\ind_{E_i}+(1-v_i)\ind_{F_i}$, where $E_i$ is the event that the label is $v_i$ or $1$ and $F_i$ the event that it is $1$. In each row $F_i$ has probability at most $p$ and $E_i$ at least $p$. So $F_i\subset E_j$ in every row before and after the change, and the mixed products do not change. The products $\ind_{E_i}\ind_{E_j}$ have the expectation $\min(1-\alpha_i,1-\alpha_j)$ in the lower row and $\min(p+\alpha_i,p+\alpha_j)$ in the upper row, which sum to $1+p-|\alpha_i-\alpha_j|$. In the original rows the sum is $1+p$. The products $\ind_{F_i}\ind_{F_j}$ are treated in the same way.

The pair $(1,3)$ loses nothing. With the first choice of $\beta_2$ we have $\alpha_1-\alpha_2=k(v_3-v_2)/v_2$, and the two pairs with asset~2 lose $L_2k(v_3-v_2)(v_1L_1+v_3L_3)$ in total. With the second choice $\gamma_2-\gamma_1=k(v_3-v_2)/(1-v_2)$, and the total loss is $L_2k(v_3-v_2)\bigl((1-v_1)L_1+(1-v_3)L_3\bigr)$. If $v_2=v_3=1$ and $\beta_2=k$, nothing is lost. The original plan attains every pair price, so the value of the new comonotone model is $W$ minus the loss. This proves \eqref{eq:rearr}.
\end{proof}

\subsection{Normalization}
Put $K=\delta\varepsilon/(\delta+\varepsilon)$. Since $v_3-v_2\le\varepsilon$ and $v_3-v_1=\delta+\varepsilon$, Lemma~\ref{lem:rearr} gives
\begin{equation}\label{eq:Kbound}
  H_3\le h_*L_2K\min\bigl\{v_1L_1+v_3L_3,\ (1-v_1)L_1+(1-v_3)L_3\bigr\}.
\end{equation}

\emph{Increment variances.} The function $\delta\varepsilon/(\delta+\varepsilon)$ is increasing in both variables, and $\delta\le p$, $\varepsilon\le1-p$. So $K\le\varrho$. The minimum in \eqref{eq:Kbound} is at most $\half(L_1+L_3)$. By \eqref{eq:vars},
\[
  H_3\le\half h\varrho L_2(L_1+L_3)=\half\tau_2(\tau_1+\tau_3).
\]
This is at most $\half S_\tau$, and at most $Q_\tau/\sqrt8$ because $\tau_1+\tau_3\le\sqrt{2(\tau_1^2+\tau_3^2)}$ and $2xy\le x^2+y^2$.

\emph{Terminal variances.} We need a sharper inequality.

\begin{lemma}\label{lem:six}
Let $s_1=\sqrt{\varrho+\delta^2/2}$ and $s_3=\sqrt{\varrho+\varepsilon^2/2}$. Then
\begin{equation}\label{eq:six}
  K\min\bigl\{v_1L_1+v_3L_3,\ (1-v_1)L_1+(1-v_3)L_3\bigr\}\le\sqrt{\varrho/6}\,\bigl(s_1L_1+s_3L_3\bigr).
\end{equation}
\end{lemma}
\begin{proof}
By homogeneity let $L_1+L_3=1$. The left side is then a concave, piecewise affine function of $L_3\in[0,1]$, and the right side is affine. It suffices to check the two endpoints and, if there is one, the kink where $v_1L_1+v_3L_3=\half$.

\emph{Endpoints.} By the reflection $p\mapsto1-p$, $v_i\mapsto1-v_{4-i}$ it suffices to take $L_3=1$ and to show $K\min(v_3,1-v_3)\le\sqrt{\varrho/6}\,s_3$. Since $\delta\le p$, we have $K\le p\varepsilon/v_3$. Put $f(t)=(t-p)\min(t,1-t)/t$ for $t\in[p,1]$. Then the left side is at most $pf(v_3)$.

Let $p\ge\frac14$. For $t\ge\half$ we have $f(t)=1+p-(t+p/t)\le(1-\sqrt p)^2$. For $t\le\half$ we have $f(t)=t-p\le\half-p=f(\half)$. Since $(1-\sqrt p)^2\le(1-p)/3$ is equivalent to $\sqrt p\ge\half$, the left side is at most
\[
  p(1-\sqrt p)^2\le\frac\varrho3\le\frac{\varrho}{\sqrt6}\le\sqrt{\varrho/6}\,s_3 .
\]

Let $p\le\frac14$. On $[\half,1]$ the function $f$ is nonincreasing because $p/t^2\le4p\le1$, while $s_3$ increases with $v_3$. So we may assume $v_3\le\half$, where $pf(v_3)=p\varepsilon$. The inequality $p\varepsilon\le\sqrt{\varrho/6}\,s_3$ is equivalent to
\[
  2\varrho^2+(\varrho-12p^2)\,\varepsilon^2\ge0 .
\]
The left side is affine in $\varepsilon^2$, so it suffices to check $\varepsilon=0$ and $\varepsilon=\half-p$. The first is clear. For the second put $p=\frac{u}{4(1+u)}$ with $u\ge0$, which covers $0\le p<\frac14$. The left side becomes
\[
  \frac{u\,(9u^3+16u^2+12u+16)}{256\,(1+u)^4}\ge0,
\]
and $p=\frac14$ follows by continuity.

\emph{Kink.} By the same reflection let $p\le\half$. At the kink the left side of \eqref{eq:six} is $K/2$. Put $\omega=K/\varrho\le1$ and $x=\delta L_1+\varepsilon L_3$. Solving for $L_1,L_3$ gives
\[
  x=2K+\Bigl(\half-p\Bigr)\frac{\varepsilon-\delta}{\delta+\varepsilon}.
\]
The function $x\mapsto\sqrt{\varrho+x^2/2}$ is convex, so $s_1L_1+s_3L_3\ge\sqrt{\varrho+x^2/2}$. After squaring, it suffices to show $x^2\ge(3\omega^2-2)\varrho$. This is clear if $3\omega^2\le2$. Otherwise $\omega>\half$. Since $\delta\le p$ we have $\frac{\varepsilon-\delta}{\delta+\varepsilon}=\frac{2K}\delta-1\ge\frac{2K}p-1$. With $K=\omega p(1-p)$ this gives
\[
  x\ge\omega(1-p)-\half+p=\omega-\half+p(1-\omega)\ge\omega-\half>0 .
\]
Finally $(\omega-\half)^2-\frac14(3\omega^2-2)=\frac14(1-\omega)(3-\omega)\ge0$ and $\varrho\le\frac14$.
\end{proof}

We have $h_*/h\le1$ and $\half(h_*/h)^2\le1-h$ for all $h\in(0,1)$. Therefore, by \eqref{eq:vars} and because $|v_i-p|\le|z_i-p|$,
\[
  \frac{h_*}h\,s_i\le\sqrt{\varrho+(1-h)(z_i-p)^2}=\frac{\sigma_i}{L_i\sqrt h}\qquad(i=1,3).
\]
Combining this with \eqref{eq:Kbound}, \eqref{eq:six} and $\sigma_2\ge L_2\sqrt{h\varrho}$ we obtain
\begin{equation}\label{eq:sixfinal}
  H_3\le\frac{\sigma_2(\sigma_1+\sigma_3)}{\sqrt6}\le\min\Bigl\{\frac{S_\sigma}{\sqrt6},\ \frac{Q_\sigma}{\sqrt{12}}\Bigr\}.
\end{equation}
The last step uses $\sigma_1+\sigma_3\le\sqrt{2(\sigma_1^2+\sigma_3^2)}$ again. This and Section~\ref{sec:scaled} prove Theorem~\ref{thm:three}. \qed

If the gap is positive, then $\sigma_1\sigma_3>0$ and $\tau_1\tau_3>0$. So $H_3<S_\sigma/\sqrt6$ and $H_3<S_\tau/2$, and the constants for the two volatility sums are not attained in this class.

\subsection{Pair prices beyond three paths}
By Proposition~\ref{prop:nested} with $m=2$ the constant for $S_\sigma$ in Theorem~\ref{thm:three} does not extend to $H_3$ for general markets. The next market, which is simpler, shows the same for $Q_\sigma$. It completes Table~\ref{tab:constants}.

\begin{proposition}\label{prop:five}
Let $0<h,p<1$, $\lambda>0$, $q=1-p$ and $r=hp$. Let assets~$1$ and~$2$ have Bernoulli terminal laws with parameter $r$. Let asset~$1$ start at $p$ with probability $h$ and at $0$ otherwise, and let asset~$2$ start at the constant $r$. Let asset~$3$ start at the constant $0$ and have the terminal law $hq\,\delta_{-\lambda p}+(1-h)\delta_0+r\,\delta_{\lambda q}$. Then
\[
  G_3=0,\qquad H_3=\lambda qr(1-h),\qquad
  \frac{H_3}{Q_\sigma}=\frac{\lambda q(1-h)}{2(1-r)+\lambda^2q}.
\]
For $\lambda=\sqrt2$ and $h=p\to0$ the last ratio, and also $H_3/Q_\tau$, tends to $1/\sqrt8$.
\end{proposition}
\begin{proof}
Only one date-one price varies, so every model is comonotone and $G_3=0$. Consider the model with the following paths.
\begin{center}
\small
\begin{tabular}{@{}ccc@{}}
\toprule
Mass & $X$ & $Y$\\
\midrule
$hr,\quad h(p-r),\quad hq$ & $(p,r,0)$ & $(1,1,\lambda q),\quad(1,0,\lambda q),\quad(0,0,-\lambda p)$\\[2pt]
$(1-h)r,\quad(1-h)(1-r)$ & $(0,r,0)$ & $(0,1,0),\quad(0,0,0)$\\
\bottomrule
\end{tabular}
\end{center}
It has the stated marginals and row means, and its value is $hr+\lambda qr(1+h)$. On the support of the terminal laws,
\[
  c_3(y)\le\lambda q\,\ind\{y_3=\lambda q\}+(1+\lambda q)\,y_i\qquad(i=1,2),
\]
since $y_1y_2\le y_i$, the product of asset~$3$ with asset~$i$ is at most $\lambda qy_i$, and the other product is at most $\lambda q\ind\{y_3=\lambda q\}$. Use $i=1$ if $X_1=0$ and $i=2$ if $X_1=p$. Taking expectations gives at most $\lambda qr+(1+\lambda q)hr$ for every model, which is the value above. For the pair prices, $Y_1=0$ if $X_1=0$, so $\E[Y_1Y_2]\le\E[Y_2\ind\{X_1=p\}]=hr$, and both other products are at most $\lambda qr$. The table attains the bounds for the pairs $(1,2)$ and $(1,3)$. For the pair $(2,3)$ alone take $Y_2=\ind\{Y_3=\lambda q\}$, which is feasible because both date-one prices are constant. So $W=hr+2\lambda qr$. The terminal variances are $r(1-r)$, $r(1-r)$ and $\lambda^2rq$. The increment variances are $rq$, $r(1-r)$ and $\lambda^2rq$.
\end{proof}

\section{Why an arbitrary optimal pair is not enough}\label{sec:short}

In this section $d=3$ and prices lie in $[0,1]$. A shorter route to a three-asset model would be the following \emph{pair extension}. Choose a pair of assets $\{i,j\}$ and let $k$ be the third. Take an optimal two-asset model for $\{i,j\}$ that is comonotone at date one, and a scalar martingale kernel from $\mu_k$ to $\nu_k$. At every date-one rank, couple $Y_i+Y_j$ and $Y_k$ by common conditional quantiles. The result lies in $\Martup(\mu,\nu)$. Among models with the given pair law that use the given third kernel at every date-one rank it is the best one, since the remaining terms of the payoff are $(Y_i+Y_j)Y_k$. One may hope that the best of the three choices of pair loses at most $\frac18$. This is false if the pair model and the kernel are not chosen with care.

\begin{proposition}\label{prop:short}
There is a market with $\Vup_3=V_3=\frac{51}{40}$ in which, for each of the three choices of the pair, some pair extension has value $\frac{43}{40}$. The loss is $\frac15>\frac18$ for all three choices.
\end{proposition}
\begin{proof}
Let every asset have date-one law $\half(\delta_{1/2}+\delta_{3/5})$. In the lower state all three terminal prices equal $\half$. In the upper state all three equal one common Bernoulli variable of mean $\frac35$. This defines the terminal law $\nu_i=\frac15\delta_0+\half\delta_{1/2}+\frac3{10}\delta_1$ and a comonotone model of value $3\,\E[Y_1^2]=3\cdot\frac{17}{40}=\frac{51}{40}$. It is optimal because $2Y_iY_j\le Y_i^2+Y_j^2$.

By symmetry it is enough to extend the pair $\{1,2\}$. Keep the scalar kernel of asset~3 from the model above. For the pair use the model with $Y_1=Y_2$ in Table~\ref{tab:short}. It is optimal for the pair, again because the two terminal prices coincide.

\begin{table}[ht]
\caption{A pair extension that loses $\frac15$. Masses are unconditional.}
\label{tab:short}
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}cccc@{}}
\toprule
Mass & Date-one state & $(Y_1,Y_2,Y_3)$ & $c_3(Y)$\\
\midrule
$1/5$ & lower & $(0,0,\half)$ & $0$\\
$1/10$ & lower & $(\half,\half,\half)$ & $3/4$\\
$1/5$ & lower & $(1,1,\half)$ & $2$\\
$1/5$ & upper & $(\half,\half,0)$ & $1/4$\\
$1/5$ & upper & $(\half,\half,1)$ & $5/4$\\
$1/10$ & upper & $(1,1,1)$ & $3$\\
\bottomrule
\end{tabular}
\end{table}

The conditional means are $\half$ in the lower state and $\frac35$ in the upper state, and the marginals are correct. In each state $Y_1+Y_2$ and $Y_3$ are comonotone, so this is a pair extension. Its value is $\frac{3}{40}+\frac25+\frac1{20}+\frac14+\frac3{10}=\frac{43}{40}$.
\end{proof}

The example is a failure of selection. Extending the diagonal pair model of the optimizer would lose nothing here, and we do not know whether a well-chosen pair extension always loses at most $\frac18$. The averaged mixture of Section~\ref{sec:mix} has no such difficulty, since its bound holds for every choice of optimal comonotone pair models.

\section{Formal and computational verification}\label{sec:verify}

\subsection{Lean formalization}
The formalization uses Lean~4.37.0 \cite{Lean4} with Mathlib \cite{Mathlib}. Laws are finitely supported functions into $\R$, and in the restricted problem the date-one support is required to be a chain. Twelve main statements are collected in \lean{PalomarChallenge.lean}, with placeholders for the proofs, and are proved in \lean{PalomarSolution.lean}. Both files use the namespace \lean{PalomarMOTComonotone}. Table~\ref{tab:palomar} relates them to the paper. The default build checks the solution and its dependencies separately from the file of statements.

\begin{table}[ht]
\caption{The twelve main Lean statements and their counterparts in the paper, for finite supports. Each declaration has the same name in both files.}
\label{tab:palomar}
\small
\begin{tabularx}{\textwidth}{@{}L{8.5cm}Y@{}}
\toprule
Declaration & Result\\
\midrule
\lean{basket_call_exact_comonotone} & Theorem~\ref{thm:call}, call dominance\\
\lean{two_branch_exact_comonotone} & Ordered branches in \eqref{eq:branches}, $f_i=0$\\
\lean{basket_call_separable_exact_comonotone} & Call plus separable terms and a constant\\
\lean{two_branch_optimum} & Common attained two-branch optimum\\
\lean{basket_call_gap_eq_zero} & Zero gap for nonnegative weights\\
\addlinespace
\lean{two_kink_gap} & Theorem~\ref{thm:dichotomy}, sum of two calls\\
\lean{spread_call_gap} & Proposition~\ref{prop:spread}, $\epsilon=0$\\
\addlinespace
\lean{two_asset_exact_comonotone} & Theorem~\ref{thm:two}, two-asset dominance\\
\lean{quadratic_gap} & Proposition~\ref{prop:market}, the two quadratic optima\\
\lean{three_asset_sharp_gap} & Theorem~\ref{thm:main}(a), $D_3=1/8$\\
\lean{volatility_gap_bound} & Theorem~\ref{thm:general}, $0\le G_d\le\frac{d-2}{d-1}S_\tau$\\
\lean{volatility_gap_sharp} & Theorem~\ref{thm:general}, supremum of $G_d/S_\tau$\\
\bottomrule
\end{tabularx}
\end{table}

The recorded default build with \texttt{lake build -{}-wfail} completed with zero warnings. The audit covers $740$ declarations in the library and the solution, including generated ones. Of these $567$ are theorems, and the twelve main statements are among them. The audit rejects new axioms and checks that each declaration depends only on a subset of \lean{[propext, Classical.choice, Quot.sound]}. Each of the twelve proofs uses exactly these three axioms.

In \lean{BasketCallExact.lean} the four-measure exchange is \lean{scalar_swap}. The steps from scalar measures to a pair of rows and then to a chain are \lean{basketCall_exchange}, \lean{Exchangeable.uncross} and \lean{exists_comonotone_of_exchangeable}. The last proof uses a vanishing positive multiple of the squared initial sum as a secondary objective. The declaration \lean{sharp_dichotomy} combines the call equality and both pairs of optima on the market \lean{sharpInit}, \lean{sharpTerm}. Tables~\ref{tab:leangen} and~\ref{tab:lean} identify further results in the library namespace \lean{MOTComonotone}.

\begin{table}[ht]
\caption{Results for $d$ assets and their Lean declarations. All are in \texttt{lean/MOTComonotone/GeneralD.lean}, for finitely supported laws on $\R$.}
\label{tab:leangen}
\small
\begin{tabularx}{\textwidth}{@{}L{6.1cm}Y@{}}
\toprule
Statement & Declaration\\
\midrule
Market models on $\R$, payoff \eqref{eq:payoff}, $S_\tau$, $S_\sigma$, $B$ & \lean{IsRealMartingaleLaw}, \lean{payoffD}, \lean{Stau}, \lean{Ssigma}, \lean{Bsum}\\\addlinespace
$V_d$, $\Vup_d$, $W$, $G_d$, $H_d$; attainment & \lean{Vd}, \lean{VdUp}, \lean{Wsum}, \lean{Gd}, \lean{Hd}; \lean{isGreatest_Vd}, \lean{isGreatest_VdUp}\\\addlinespace
Lemma~\ref{lem:M}(i): maximum and comonotone coupling & \lean{isGreatest_Mreal}, \lean{E_mul_eq_Mreal}, \lean{rearrangement}\\\addlinespace
Lemma~\ref{lem:M}(ii), (iii): concavity, $C_{ij}\ge0$ & \lean{Mreal_concave}, \lean{excess_concave}, \lean{excess_nonneg}\\\addlinespace
Agreement of $M$ with the layer formula on $[0,1]$ & \lean{Mreal_eq_M}\\\addlinespace
Theorem~\ref{thm:two} on $\R$; optimal pair models & \lean{two_asset_reduction_real}, \lean{exists_optimal_pair}\\\addlinespace
Averaged laws and inequality \eqref{eq:avg}, outer terms & \lean{avgLaw}, \lean{averaged_excess}\\\addlinespace
Definition~\ref{def:mix}, membership in Lemma~\ref{lem:feasible}, bound \eqref{eq:loss} & \lean{IsAveragedMixture}, \lean{averaged_mixture}\\\addlinespace
Bound \eqref{eq:cs}; $S_\tau\le S_\sigma$ & \lean{pairValue_sub_le}, \lean{Stau_le_Ssigma}\\\addlinespace
Theorem~\ref{thm:general}, chain \eqref{eq:chain} & \lean{general_gap_bounds}, \lean{general_gap_volatility}\\\addlinespace
Proposition~\ref{prop:leaves} for $h=\frac1{d-1}$, $p=\half$ & \lean{star_market}, \lean{star_Stau}, \lean{star_last_le}, \lean{starFree_card}\\\addlinespace
Theorem~\ref{thm:general}, equality with $W-B$; limit \eqref{eq:leafratio} & \lean{general_sharpness}\\\addlinespace
Values of the first two suprema in \eqref{eq:sup} & \lean{isLUB_gap_ratio}\\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[ht]
\caption{Results for three assets on $[0,1]$ and for two assets, and their Lean declarations. Files are in \texttt{lean/MOTComonotone/}. All names in both tables are in the namespace \texttt{MOTComonotone}.}
\label{tab:lean}
\small
\begin{tabularx}{\textwidth}{@{}L{4.4cm}YL{4.45cm}@{}}
\toprule
Statement & Declaration & File\\
\midrule
Market models, comonotone laws, payoff \eqref{eq:payoff} for $d=3$ & \lean{IsMartingaleLaw}, \lean{IsComonotone}, \lean{payoff} & \lean{Defs.lean}\\\addlinespace
Lemma~\ref{lem:chain}, finite support: existence; uniqueness for two assets & \lean{exists_chain_coupling}, \lean{chain_unique} & \lean{Coupling.lean}\\\addlinespace
Lemma~\ref{lem:M}(iv), finite support & \lean{isGreatest_M}, \lean{M_eq_layerMoment}; midpoint concavity \lean{layerMoment_half} & \lean{Coupling.lean}, \lean{MixtureBound.lean}\\\addlinespace
Proposition~\ref{prop:market}, $V_3=1$ & \lean{sharp_unrestricted_optimum} & \lean{SharpMarket.lean}\\\addlinespace
Proposition~\ref{prop:market}, $\Vup_3=\frac78$, and certificate \eqref{eq:dual} & \lean{sharp_comonotone_optimum}, \lean{sharp_comonotone_le} & \lean{SharpMarket.lean}\\\addlinespace
Lemma~\ref{lem:exchange}, finite support in $[0,1]^2$ & \lean{exchange}; halves in \lean{exists_halves} & \lean{TwoAssetReduction.lean}\\\addlinespace
Theorem~\ref{thm:two} on $[0,1]$ & \lean{two_asset_reduction}; exchange step \lean{uncross}; compactness \lean{exists_max_initial} & \lean{TwoAssetReduction.lean}\\\addlinespace
Conditional laws and their means & \lean{disintegration}, \lean{IsMartingaleLaw.kernel_mean} & \lean{Kernel.lean}\\\addlinespace
Proposition~\ref{prop:mix} for $d=3$ with Lemma~\ref{lem:scalar} & \lean{mix_at_rank}, \lean{mixture_bound} & \lean{MixtureBound.lean}\\\addlinespace
Lemma~\ref{lem:scalar}, inequality & \lean{scalar_lemma} & \lean{ScalarLemma.lean}\\\addlinespace
Reduction, complementation, Case~I, bound \eqref{eq:box}, Case~II & \lean{extreme_reduction}, \lean{cyc_compl}, \lean{caseI}, \lean{boxed_bound}, \lean{caseII} & \lean{ScalarLemma.lean}\\\addlinespace
Theorem~\ref{thm:main}(a), upper bound on the error, $R=1$ & \lean{main_upper_bound}, \lean{main_upper_bound_three} & \lean{MainTheorem.lean}\\\addlinespace
Theorem~\ref{thm:main}(a), attainment and $D_3=\frac18$ & \lean{main_sharpness}, \lean{sharp_gap} & \lean{MainTheorem.lean}\\\addlinespace
Proposition~\ref{prop:short} & \lean{pair_shortcut_fails} & \lean{SharpMarket.lean}\\\addlinespace
Axiom check of all declarations & final command & \lean{Audit.lean}\\
\bottomrule
\end{tabularx}
\end{table}

The following results lie outside the formalization.
\begin{itemize}[leftmargin=2em]
\item All extensions beyond finite support, Remark~\ref{rem:signs}, Lemma~\ref{lem:static}, Theorem~\ref{thm:lp} and Corollary~\ref{cor:sparse}, the individual strike values and integral argument in Section~\ref{sec:dichotomy}, and Proposition~\ref{prop:spread} for $\epsilon>0$.
\item In Theorem~\ref{thm:general}, the value of the third supremum in \eqref{eq:sup} with Proposition~\ref{prop:nested}, the statements on attainment, and Proposition~\ref{prop:leaves} for other values of $h$ and $p$.
\item In Theorem~\ref{thm:main}, the scaling to intervals of length $R$ and part (b), with Proposition~\ref{prop:mix} for $d\ge4$ and Proposition~\ref{prop:growth}.
\item The middle term of \eqref{eq:avg}, and uniqueness in Lemma~\ref{lem:chain} for $d\ge3$. The identity \eqref{eq:mixvalue} is used in the proof of \lean{averaged_mixture} but is not stated separately.
\item Theorem~\ref{thm:three} and everything else in Section~\ref{sec:three}.
\item The identity $W=1$ for the sharp market of Section~\ref{sec:market}, which is not stated separately in this normalization, the optimality claim in Lemma~\ref{lem:scalar}, Remark~\ref{rem:tight} and Appendix~\ref{app:dual}.
\item Strassen's theorem. The formal dominance and attainment results take a feasible law as input.
\end{itemize}
In Lean, finite couplings on chains replace uniform ranks, and a finite sum over thresholds replaces \eqref{eq:Munit}. In \lean{GeneralD.lean}, affine rescaling extends Lemma~\ref{lem:M}(i) and Theorem~\ref{thm:two} from the unit interval to arbitrary finite supports. The scalar argument uses induction on support size and pointwise affine bounds in Case~II.

\FloatBarrier
\subsection{Independent computational checks}\label{sec:numeric}
The standalone script \path{verify/verify_basket_collapse.py} assembles two linear programs for the same market. One is \eqref{eq:lpobj}--\eqref{eq:lp}. The other has a variable $\pi(x,y)$ for every pair of grid points, with all scalar marginals as constraints and the equation $\sum_y (y_i-x_i)\pi(x,y)=0$ for each $x$ and $i$. The calculation is reproduced from the source directory by
\begin{center}
\small\texttt{python3 -B -W error verify/verify\_basket\_collapse.py}
\end{center}

Each asset has two initial atoms, obtained as the ordered means of two random positive probability vectors on $\{0,16,32\}$ with denominator $16$. We mix them using a random initial mass with denominator $128$ to obtain the terminal marginal. The initial split points are distinct. Basket weights are positive integers. The script calls a market \emph{binding} when its martingale price is strictly below the price under the common terminal quantile without martingale constraints. Lemma~\ref{lem:static} identifies this benchmark with the static maximum.

With seed $20261226$, the first $165$ three-asset draws yielded $32$ binding cases. On these the two floating-point prices differed by at most about $2.8422\cdot10^{-14}$, and the rational optima agreed in all $165$ draws. For every solve, including those timed below, the script reconstructs rational primal and dual vectors from the numerical output. For a maximization problem with data $(A,b,c)$ it checks
\[
 x\ge0,\qquad Ax=b,\qquad A^\top u\ge c,\qquad c^\top x=b^\top u
\]
in rational arithmetic, after scaling masses to integers. The checks certify optimality for the particular matrices constructed.

\begin{table}[ht]
\caption{Binding markets with two initial and three terminal atoms per asset. Times are median wall-clock milliseconds over five calls to the solver, excluding assembly and rational certification. Only the three-asset full LP was timed.}
\label{tab:benchmark}
\small
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$d$ & $R$ & Full variables & Reduced variables & Equalities & Reduced ms & Full ms\\
\midrule
3 & 4 & 216 & 76 & 45 & 0.520542 & 1.143334\\
5 & 6 & 7\,776 & 186 & 105 & 0.851459 & \textemdash\\
10 & 11 & 60\,466\,176 & 671 & 360 & 2.975458 & \textemdash\\
20 & 21 & 3\,656\,158\,440\,062\,976 & 2\,541 & 1\,320 & 18.817750 & \textemdash\\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:benchmark} uses the first binding three-asset case and the first binding draw at each subsequent dimension in the same random stream. The run used Python~3.9.6, NumPy~2.0.2 and SciPy~1.13.1 on Darwin arm64. The timer covers only the call to \texttt{linprog} with the HiGHS dual simplex method. Timings vary with the machine and its load.

The earlier quadratic verification scripts archived at \href{https://doi.org/10.5281/zenodo.25570891}{doi:10.5281/zenodo.25570891} use integer or rational checks for the sharp market, scalar inequalities on finite grids and selected primal and dual certificates. The accompanying floating-point searches test examples and are separate from the proofs.

\FloatBarrier
\section{Scope and use of AI systems}

\subsection*{Scope}
All results concern two dates. Theorem~\ref{thm:call} holds for Borel marginals with finite first moments, and the quadratic bounds for finite second moments. The linear program of Theorem~\ref{thm:lp} needs finite supports. We leave open the exact constants on the unit cube for $d\ge4$, the values enclosed by intervals in Table~\ref{tab:constants}, and whether $\sup H_d/S_\tau$ is attained.

The twelve statements of Table~\ref{tab:palomar} are proved in Lean for finite supports. The extension to Borel marginals and the linear program are proved only in the text. The Python script certifies the optima of individual linear programs in exact arithmetic. Its timings and floating-point comparisons are empirical.

\subsection*{Use of AI systems}
The author used large language models extensively to search for extremal markets, derive proofs, develop the Lean formalization and Python verifiers, and draft and revise the manuscript. Separate AI-assisted reviews examined the arguments and the descriptions of the formal and numerical checks. The author takes responsibility for the statements, proofs and interpretation of the computations.

\appendix
\section{A second proof of the two-asset reduction by duality}\label{app:dual}

We give a dual proof of Theorem~\ref{thm:two} for finitely supported marginals. It is closer in spirit to the argument of \cite{HLPS}, but it uses only finite linear programming and so needs no irreducibility.

Let $\Gamma=\supp\nu_1\times\supp\nu_2$ and fix functions $\psi_i$ on $\supp\nu_i$. Put $f(y)=y_1y_2-\psi_1(y_1)-\psi_2(y_2)$ on $\Gamma$. On the rectangle $K$ spanned by $\Gamma$ define
\[
  \widehat f(x)=\max\{\E f(Z):\ Z\in\Gamma,\ \E Z=x\}.
\]
This is the smallest concave function on $K$ that dominates $f$ on $\Gamma$. It is continuous and piecewise affine. By convex order all date-one states lie in $K$.

\begin{lemma}\label{lem:G}
$\widehat f$ is supermodular on $K$.
\end{lemma}
\begin{proof}
If $K$ is a segment or a point, $\widehat f$ depends on one variable and there is nothing to prove. Let $K$ have nonempty interior.

\emph{Contact points form a chain.} Let $L$ be affine with $L\ge f$ on $\Gamma$, and suppose $L=f$ at two incomparable points $y,y'\in\Gamma$. The points $y\wedge y'$ and $y\vee y'$ belong to $\Gamma$ because $\Gamma$ is a product. The product $y_1y_2$ is strictly supermodular and the $\psi_i$ cancel, so
\begin{align*}
  f(y\wedge y')+f(y\vee y')&>f(y)+f(y')=L(y)+L(y')\\
  &=L(y\wedge y')+L(y\vee y')\ge f(y\wedge y')+f(y\vee y'),
\end{align*}
a contradiction. The second equality uses that $L$ is affine and $y+y'=y\wedge y'+y\vee y'$.

\emph{Slopes of edges.} The maximal regions on which $\widehat f$ is affine are polygons that subdivide $K$. Each is the convex hull of the points of $\Gamma$ at which the corresponding affine function touches $f$. The endpoints of an edge are two such contact points for one affine function, so they are comparable. Every edge is therefore vertical or has slope $\ge0$.

\emph{Gradient jumps.} Consider a vertical line $\{x_1=\text{const}\}$ that contains no vertex of the subdivision. All but finitely many vertical lines have this property. Such a line contains no vertical edge, and it meets every other edge in a relative interior point. Move up along the line, in the direction of increasing $x_2$, and cross an interior edge of slope $m\ge0$. Let $J=(J_1,J_2)$ be the gradient of $\widehat f$ above the edge minus the gradient below. Concavity along the vertical line gives $J_2\le0$. Since $\widehat f$ is continuous along the edge, whose direction is $(1,m)$, we have $J_1+mJ_2=0$. Hence $J_1=-mJ_2\ge0$. For a horizontal edge $m=0$ and $J_1=0$. So $\partial_1\widehat f(x_1,x_2)$ is nondecreasing in $x_2$ along the line, wherever it is defined.

\emph{Integration.} Let $x_2<x'_2$ be two heights that contain no horizontal edge. For all but finitely many $x_1$ the points $(x_1,x_2)$ and $(x_1,x'_2)$ lie on no edge, and $\partial_1\widehat f(x_1,x_2)\le\partial_1\widehat f(x_1,x'_2)$. Integrating over $x_1\in[r,r']$ gives
\[
  \widehat f(r',x_2)-\widehat f(r,x_2)\le \widehat f(r',x'_2)-\widehat f(r,x'_2).
\]
The finitely many excluded heights, and the boundary of $K$, follow by continuity.
\end{proof}

\begin{proof}[Second proof of Theorem~\ref{thm:two}]
Let $X^\uparrow$ have the comonotone law with marginals $\mu_1,\mu_2$. Then $\E \widehat f(X)\le\E \widehat f(X^\uparrow)$ for every coupling $X$ of $\mu_1$ and $\mu_2$. To see this, choose among the maximizers of $\E \widehat f(X)$ one that also maximizes $\E[X_1X_2]$. If two incomparable states had positive mass, moving equal small masses to their meet and join would keep the marginals, would not decrease $\E \widehat f$, and would increase $\E[X_1X_2]$. So this maximizer is comonotone.

The linear program for $\max\E[Y_1Y_2]$ over $\Martup(\mu,\nu)$ is feasible and bounded, so it has an optimal dual solution. It consists of row prices $\phi(x)$ and hedges $h(x)$ for the states $x$ of $X^\uparrow$, and of terminal prices $\psi_1,\psi_2$, with
\[
  \phi(x)+\psi_1(y_1)+\psi_2(y_2)+h(x)\cdot(y-x)\ge y_1y_2\qquad(y\in\Gamma).
\]
Use these $\psi_i$ in the definition of $\widehat f$. Averaging the inequality over a law on $\Gamma$ with mean $x$ gives $\phi(x)\ge \widehat f(x)$ for every state $x$ of $X^\uparrow$. Now let $\pi\in\Mart(\mu,\nu)$ be arbitrary. Conditionally on $X$, the law of $Y$ is carried by $\Gamma$ and has mean $X$. So
\[
  \E_\pi[Y_1Y_2]\le\sum_i\int\psi_i\dd\nu_i+\E \widehat f(X)\le\sum_i\int\psi_i\dd\nu_i+\E \widehat f(X^\uparrow)
  \le\sum_i\int\psi_i\dd\nu_i+\E\phi(X^\uparrow).
\]
By strong duality the last expression is the maximum over $\Martup(\mu,\nu)$.
\end{proof}

\end{document}